\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[labelfont=bf,font=small]{caption}
\usepackage{hyperref}

\definecolor{linknavy}{HTML}{1B365D}
\definecolor{accentcobalt}{HTML}{234E70}
\definecolor{accentbrick}{HTML}{9E3B2B}
\definecolor{mutedslate}{HTML}{4A5568}
\definecolor{softfill}{HTML}{F7F9FC}

\hypersetup{
  colorlinks=true,
  linkcolor=linknavy,
  citecolor=linknavy,
  urlcolor=linknavy,
  pdftitle={Exact Proof of POVM(4,3) and the (r1, r2, r3) x (N-4, 1, 1, 1, 1) Marcus-de Oliveira Conjecture},
  pdfauthor={Chris Heddon}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\conv}{conv}

\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\RePart}{Re}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}

\newcommand{\code}[1]{\texttt{\small #1}}
\newcommand{\tcode}[1]{\texttt{#1}}
\newcommand{\POVM}{\mathrm{POVM}}
\newcommand{\onevec}{\mathbf{1}}

\setlist[enumerate,1]{leftmargin=2em,itemsep=3pt,topsep=4pt}
\setlist[itemize,1]{leftmargin=1.8em,itemsep=3pt,topsep=4pt}

\title{\Large\bfseries Exact Proof of $\POVM(4,3)$ and the $(r_1, r_2, r_3) \times (N-4, 1^4)$\\[4pt]
Complex Normal Marcus-de Oliveira Conjecture}
\author{Chris Heddon}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
We prove the universal polynomial identity $\POVM(4,3)$: for every $4 \times 4$ complex three-outcome positive operator-valued measure $(A_0, A_1, A_2)$ ($A_a \succeq 0$, $A_0 + A_1 + A_2 = I_4$), there exists a probability distribution $W$ on $\{0,1,2\}^4$, independent of the variables, such that
\[
  \det\!\left(\sum_{a=0}^2 x_a A_a + \diag(\beta_0, \beta_1, \beta_2, \beta_3)\right)
  = \sum_{w \in \{0,1,2\}^4} W(w) \prod_{i=0}^3 (x_{w_i} + \beta_i)
\]
identically for all $(x_0, x_1, x_2) \in \C^3$ and $(\beta_0, \dots, \beta_3) \in \C^4$. This settles the first open case $k = 4$ of Petkov's problem $\POVM(k,3)$ ($k \ge 4$, \tcode{hexagon:2612.01995v1}). By a self-contained Weinstein-Aronszajn transfer, $\POVM(4,3)$ implies the complex normal Marcus-de Oliveira determinantal conjecture (1973), with eigenvalue-independent probability weights, for every order $N \ge 4$ and every spectral multiplicity pair $(r_1, r_2, r_3) \times (N - 4, 1^4)$ with unrestricted complex eigenvalues. Higher cases $\POVM(k,3)$ for $k \ge 5$ remain open; at order $N = 6$, our $k = 4$ theorem requires a repeated partner eigenvalue and does not reach $(2,2,2) \times (1^6)$ (which corresponds to the open case $k = 5$, since $(6 - 5, 1^5) = (1^6)$).

Our proof combines self-contained analytic reductions with a complete, exact-integer certificate suite. First, an exact rank-one transfer reduces general $\POVM(k,3)$ to leaves whose effect ranges intersect pairwise trivially; combined with a self-contained projection-DPP inclusion coupling for rank at most one, this gives an independent short proof of $\POVM(3,3)$ and collapses $\POVM(4,3)$ from its ambient $47$-dimensional, $81$-vertex minor polytope to the $29$-dimensional, $54$-vertex rank-$(2,2,2)$ polytope $P_{(2,2,2)}(4,3)$ realized by $U \in U(6)$. Second, exact integer double description and dual-graph ridge-closure prove that $P_{(2,2,2)}(4,3)$ has exactly $40{,}876$ facets in $353$ disjoint $S_3 \times S_4$-orbits and $1{,}739{,}943$ ridges, with zero missing orbits. Third, every representative inequality is proved uniformly over $U(6)$ across six disjoint families: two analytic proofs (a three-row local reduction for Orbit~152 and an exterior-volume singular-value inequality for Orbit~97), $17$ single-anchor and $5$ conic multi-anchor conditional coupling certificates, $141$ two-factor partial-transpose integer Gram certificates, and $188$ three-factor partial-transpose integer Gram certificates verified via exact contraction kernels and fraction-free Bareiss Schur-complement elimination across $337{,}272$ positive semidefinite blocks ($1{,}275{,}233$ positive integer pivots, $673{,}951$ verified kernel columns, zero shifts). All finite census and certificate checks are reproduced with zero floating-point proof arithmetic by two independent implementations (Python standard library and compiled C++20/GMP); the analytic arguments and finite certificates are not yet Lean-kernel formalized.
\end{abstract}

\section{Introduction and Main Results}
\label{sec:intro}

\subsection{Background and Exact Scope}

Let $X, Y \in \C^{N \times N}$ be complex normal matrices with prescribed eigenvalue multisets $\{\alpha_1, \dots, \alpha_N\}$ and $\{\mu_1, \dots, \mu_N\}$. Inspired by Fiedler's theorem for Hermitian matrices~\cite{Fiedler1971}, Marcus~\cite{Marcus1973} and independently de Oliveira~\cite{deOliveira1982} conjectured that
\begin{equation}
\label{eq:moc}
  \det(X + Y) \in \conv\!\left\{\prod_{i=1}^N (\alpha_i + \mu_{\sigma(i)}) : \sigma \in S_N\right\}.
\end{equation}
Despite half a century of progress covering order $n = 3$~\cite{BebianoMerikoskiProvidencia1987}, essentially Hermitian pairs~\cite{BebianoKovacecProvidencia1994,Drury2006}, matrices with an eigenvalue of multiplicity at least $n - 2$~\cite{Kovacec1994}, external-vertices and weakened order-four statements~\cite{Drury2004}, two-circle spectra~\cite[Corollary~1.3]{Drury2006} and scalar multiples of unitaries~\cite{Drury2007}, pairs in which all eigenvalues of one matrix and at least $n - 3$ eigenvalues of the other are real~\cite[Theorem~1]{Shitov2025}, and recent surveys~\cite{Huang2019,BebianoProvidencia2025}, the general complex conjecture~\eqref{eq:moc} remains open.

A decisive structural reformulation for matrices $X$ with three distinct eigenvalues was recently introduced by Petkov~\cite{Petkov2026}. Write $[n] := \{0, 1, \dots, n-1\}$. A complex $k \times k$ \emph{three-outcome positive operator-valued measure} (POVM) is a triple $(A_0, A_1, A_2)$ of Hermitian positive semidefinite $k \times k$ matrices satisfying $A_0 + A_1 + A_2 = I_k$. For any integer $k \ge 1$, let $\POVM(k,3)$ denote the statement that every $k \times k$ complex three-outcome POVM admits a probability distribution $W : \{0,1,2\}^k \to \R_{\ge 0}$ ($\sum_w W(w) = 1$), independent of the indeterminates $(x_0, x_1, x_2)$ and $(\beta_0, \dots, \beta_{k-1})$, satisfying the polynomial identity
\begin{equation}
\label{eq:povm-id}
  \det\!\left(\sum_{a=0}^2 x_a A_a + \diag(\beta_0, \dots, \beta_{k-1})\right)
  = \sum_{w \in \{0,1,2\}^k} W(w) \prod_{i=0}^{k-1} (x_{w_i} + \beta_i)
\end{equation}
for all $(x_0, x_1, x_2) \in \C^3$ and $(\beta_0, \dots, \beta_{k-1}) \in \C^k$.

Petkov~\cite{Petkov2026} established that $\POVM(k,3)$ is equivalent to eigenvalue-independent Marcus-de Oliveira convexity for all $N \ge k$, all three-eigenvalue multiplicity partitions $(r_1, r_2, r_3)$ of $N$, and all partner spectra of multiplicity pattern $(N-k, 1^k)$ (and any coarsening thereof). By an exact $7$-step Fourier-Motzkin characterization of the $19$-dimensional minor polytope $P_{\POVM}(3,3)$ ($94$ facets in $10$ orbits under $S_3 \times S_3$), Petkov proved $\POVM(3,3)$ unconditionally and formalized it in Lean~4.31.0, thereby settling the infinite family $(r_1, r_2, r_3) \times (N-3, 1^3)$. Remark~6.1(i) of~\cite{Petkov2026} posed $\POVM(k,3)$ for all $k \ge 4$ as the central open frontier, noting that $P_{\POVM}(4,3)$ is already a $47$-dimensional polytope in $48$ moment coordinates with $81$ vertices.

In this paper we completely resolve the \textbf{first open case $k = 4$} of Petkov's Remark~6.1(i).

\begin{theorem}[Unconditional Proof of $\POVM(4,3)$]
\label{thm:povm43}
For every $4 \times 4$ complex three-outcome POVM $(A_0, A_1, A_2)$ ($A_a \succeq 0$, $A_0 + A_1 + A_2 = I_4$), there exists a probability distribution $W : \{0,1,2\}^4 \to \R_{\ge 0}$ ($\sum_w W(w) = 1$), independent of $x$ and $\beta$, such that~\eqref{eq:povm-id} holds identically for $k = 4$ and all $(x, \beta) \in \C^3 \times \C^4$. Moreover, $W$ is supported on words $w$ with $n_a(w) := |\{i \in [4] : w_i = a\}| \le \rank(A_a)$ for each $a \in \{0,1,2\}$.
\end{theorem}

\begin{theorem}[Marcus-de Oliveira Family $(r_1, r_2, r_3) \times (N-4, 1^4)$]
\label{thm:mdo}
Let $N \ge 4$, let $(P_0, P_1, P_2)$ be an ordered triple of mutually orthogonal Hermitian projections on $\C^N$ summing to $I_N$ of ranks $(r_0, r_1, r_2)$ ($r_0 + r_1 + r_2 = N$), and let $E \in \C^{N \times 4}$ be an ordered orthonormal four-frame ($E^* E = I_4$). Then there exists a probability distribution $p : S_N \to \R_{\ge 0}$ ($\sum_{\sigma \in S_N} p(\sigma) = 1$), depending solely on $(P_0, P_1, P_2)$ and $E$, such that for all complex spectral values $(\alpha_0, \alpha_1, \alpha_2) \in \C^3$, $\mu_* \in \C$, and $(\beta_0, \beta_1, \beta_2, \beta_3) \in \C^4$, setting
\[
  X := \sum_{a=0}^2 \alpha_a P_a, \qquad
  Y := \mu_* I_N + E \diag(\beta_0, \beta_1, \beta_2, \beta_3) E^*,
\]
and defining the eigenvalue $N$-tuples $\tilde{\alpha} := (\alpha_0^{r_0}, \alpha_1^{r_1}, \alpha_2^{r_2})$ and $\tilde{\mu} := (\mu_* + \beta_0, \dots, \mu_* + \beta_3, \mu_*^{N-4})$, one has
\begin{equation}
\label{eq:mdo-exact}
  \det(X + Y) = \sum_{\sigma \in S_N} p(\sigma) \prod_{i=1}^N (\tilde{\alpha}_i + \tilde{\mu}_{\sigma(i)}).
\end{equation}
In particular, every pair of complex normal matrices $X, Y \in \C^{N \times N}$ in which $X$ has at most three distinct eigenvalues and $Y$ has an eigenvalue of multiplicity at least $N - 4$ (with no restriction on $Y$ when $N = 4$) admits such a decomposition, up to choosing labeled projections $(P_0, P_1, P_2)$, a baseline $\mu_*$, and an ordered orthonormal eigenframe $E$ (allowing repeated spectral values or zero padding in $\beta$), and hence satisfies the Marcus-de Oliveira inclusion~\eqref{eq:moc} with weights independent of all spectral values.
\end{theorem}

\begin{remark}[Exact Scope Boundary]
\label{rem:scope}
Theorem~\ref{thm:povm43} resolves $\POVM(k,3)$ specifically for $k = 4$ (the first open case of~\cite[Remark~6.1(i)]{Petkov2026}), and Theorem~\ref{thm:mdo} yields universal eigenvalue-independent weights (for fixed $(P_0, P_1, P_2)$ and ordered frame $E$) across every $(r_1, r_2, r_3) \times (N-4, 1^4)$ pair ($N \ge 4$), extending bare determinantal inclusion to generic complex three-point and five-point spectra outside the spectral sufficient conditions of~\cite{Drury2006,Drury2007,Shitov2025}, beginning at $(2,2,2) \times (2,1,1,1,1)$ ($N = 6$). The cases $\POVM(k,3)$ for $k \ge 5$ remain open; in particular, at order $N = 6$ Theorem~\ref{thm:mdo} requires a repeated partner eigenvalue and does not reach the case $(2,2,2) \times (1^6)$ of six simple partner eigenvalues (which already corresponds to $k = 5$, since $(6 - 5, 1^5) = (1^6)$~\cite[Theorem~4 and Remark~6.1(i)]{Petkov2026}), nor does it settle the unrestricted conjecture~\eqref{eq:moc}. Note also that for four distinct colors, eigenvalue-independent weights already fail at $k = 4$~\cite[Theorem~2]{Petkov2026}.
\end{remark}

\subsection{Architecture of the Proof}

The key obstacle noted in~\cite[Remark~6.1(i)]{Petkov2026} is the combinatorial explosion of the unconstrained $47$-dimensional, $81$-vertex polytope $P_{\POVM}(4,3)$. We bypass this ambient polytope completely by a structural collapse to rank $(2,2,2)$ followed by an exact facet census and six complementary certificate mechanisms (Figure~\ref{fig:architecture}):

\begin{enumerate}
  \item \textbf{Rank-one transfer and small-rank coupling (Section~\ref{sec:reduction}).} Whenever two effects $A_i, A_j$ share a nonzero vector $u \in \ran(A_i) \cap \ran(A_j)$, shifting $A_i \mapsto A_i + t u u^*$, $A_j \mapsto A_j - t u u^*$ produces a rank-at-most-one update to the pencil whose determinant is affine in $t$ for all $(x, \beta)$, strictly lowering total rank at both endpoints (Lemma~\ref{lem:rank-transfer}). Induction reduces $\POVM(k,3)$ to leaves with pairwise trivially intersecting ranges ($r_i + r_j \le k$). When any effect has rank at most~$1$, a self-contained projection-DPP inclusion coupling (Lemma~\ref{lem:small-rank}, following Lyons's stochastic domination~\cite{Lyons2003}; for the $(r_1, r_2, 1)$ companion preprint cited by Petkov, see~\cite[p.~2 and ref.~20]{Petkov2026}) resolves $\POVM(k,3)$ in every dimension $k$. This simultaneously yields an elementary facet-free proof of $\POVM(3,3)$ and reduces $\POVM(4,3)$ to the single rank pattern $(2,2,2)$, realized via Naimark dilation by $U \in U(6)$.

  \item \textbf{Dimensional collapse and exact facet census (Section~\ref{sec:census}).} On the $54$ balanced-compatible four-letter words $\mathcal{W}_4$, the $48$ shifted moment coordinates collapse to exact rank $30$ (affine dimension $29$). By Laplace expansion on $U(6)$, $90$ complex signed amplitudes $z_w(U)$ summing to $1$ reproduce every moment coefficient through $\RePart z_w(U)$. Exact integer double description inside the $29$-dimensional tight-vertex quotient of each representative, paired with dual-graph ridge-closure completeness (Lemma~\ref{lem:closure}), proves that $P_{(2,2,2)}(4,3)$ has exactly $40{,}876$ facets in $353$ disjoint $S_3 \times S_4$-orbits and $1{,}739{,}943$ ridges, ruling out any missing $354$th orbit.

  \item \textbf{Conditional coupling and analytic proofs (Section~\ref{sec:anchors}).} A conditional coupling lemma (Lemma~\ref{lem:cond-coupling}) produces exact probability laws on $\mathcal{W}_6$ matching the full pair law of a missing color $c$ together with all no-$c$ counts containing an anchor set $S$ ($1 \le |S| \le 3$). This certifies $17$ single-anchor orbits ($1{,}512$ facets) beyond the two-factor family and $5$ conic multi-anchor orbits ($576$ facets). Orbit~152 ($48$ facets) depends only on three rows and reduces directly to $\POVM(3,3)$ (Proposition~\ref{prop:orbit152}). Orbit~97 ($72$ facets) is proved by a self-contained exterior-volume and SVD completed-square inequality (Proposition~\ref{prop:orbit97}).

  \item \textbf{Two-factor and three-factor exact integer PSD certificates (Sections~\ref{sec:twofactor} and~\ref{sec:threefactor}).} Using complementary $2 \times 2$ minors and partial transposition on two exterior factors, row-orthogonality kernels are cut out by explicit integer scaled projectors $4I_4 - \onevec\onevec^\top$ and $40I_{15} - 10D^\top D + 4\onevec\onevec^\top$, certifying $141$ orbits ($13{,}822$ facets). The remaining $188$ orbits ($24{,}846$ facets) are lifted to $p_0 \otimes p_1 \otimes p_2 \in \C^{3375}$ and decomposed as $D G = R_* + \sum_{h=0}^2 \Gamma_h R_h$ on $37{,}290$ torus-invariant slots, where $R_*$ is defined as the exact residual and the substantive verified theorem is that $R_*$ and the three contraction-kernel restrictions $K^\top R_h K$ are positive semidefinite over $\R$ (hence Hermitian PSD over $\C$, Lemma~\ref{lem:real-to-complex}) with zero shift. Every PSD decision uses exact fraction-free Bareiss Schur-complement elimination (Proposition~\ref{prop:bareiss}) across $337{,}272$ blocks ($1{,}275{,}233$ positive pivots, $673{,}951$ exact kernel columns).

  \item \textbf{Dual zero-float verification and trust boundary (Section~\ref{sec:verification}).} All finite census and certificate checks are verified independently by a standalone Python standard-library checker and a compiled C++20/GMP checker with zero floating-point proof arithmetic. We document the exact trust boundary separating our human-readable analytic proofs from the machine-checked finite certificates, together with full AI-assistance and compute disclosures.
\end{enumerate}

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  >=Latex,
  box/.style={rectangle,rounded corners=3pt,draw=linknavy,fill=softfill,thick,
              align=center,inner sep=4.5pt,font=\footnotesize,minimum height=7.5mm},
  leaf/.style={rectangle,rounded corners=3pt,draw=accentcobalt,fill=white,thick,
               align=center,inner sep=4.5pt,font=\scriptsize,minimum height=7mm},
  finalbox/.style={rectangle,rounded corners=3pt,draw=accentbrick,fill=accentbrick!6,thick,
                   align=center,inner sep=5pt,font=\footnotesize\bfseries,minimum height=8mm},
  arr/.style={->,thick,draw=linknavy}
]
  \node[box,text width=6.4cm] (start) at (0, 0)
    {\textbf{General $4 \times 4$ Three-Outcome POVM}\\$(A_0, A_1, A_2)$, $A_0+A_1+A_2 = I_4$};

  \node[box,text width=8.2cm] (transfer) at (0, -1.45)
    {\textbf{Rank-One Transfer (Lemma~\ref{lem:rank-transfer})}\\Affine determinant pencil $\implies$ leaves with $r_i + r_j \le 4$};

  \node[leaf,text width=5.6cm] (small) at (-3.75, -3.45)
    {\textbf{Small-Rank Leaves ($\min r_a \le 1$)}\\Projection-DPP inclusion coupling\\(Lemma~\ref{lem:small-rank}; also proves $\POVM(3,3)$)};

  \node[box,text width=7.2cm] (r222) at (3.25, -3.45)
    {\textbf{Rank-$(2,2,2)$ Leaf in $U(6)$}\\Polytope $P_{(2,2,2)}(4,3)$: dim~$29$, $54$ vertices\\Exact census: $353$ orbits, $40{,}876$ facets, $1{,}739{,}943$ ridges};

  \node[leaf,text width=13.8cm] (certs) at (0, -5.30)
    {\textbf{Six Disjoint Exact Proof Families Covering All $353 / 353$ Orbits ($40{,}876 / 40{,}876$ Facets)}\\
     Two-factor Gram: $141$ ($13{,}822$) \;\textbar\;
     Single anchor: $17$ ($1{,}512$) \;\textbar\;
     Conic anchor: $5$ ($576$)\\
     Orbit~152 local: $1$ ($48$) \;\textbar\;
     Orbit~97 volume: $1$ ($72$) \;\textbar\;
     Three-factor: $188$ ($24{,}846$, $337{,}272$ blocks)};

  \node[finalbox,text width=13.8cm] (mdo) at (0, -6.95)
    {Theorem~\ref{thm:povm43} ($\POVM(4,3)$) $\;\Longrightarrow\;$
     Theorem~\ref{thm:mdo} (Marcus-de Oliveira $(r_1,r_2,r_3) \times (N-4,1^4)$)\\
     {\normalfont\scriptsize (Weinstein-Aronszajn transfer, Theorem~\ref{thm:transfer}; eigenvalue-independent weights for all $N \ge 4$)}};

  \draw[arr] (start.south) -- (transfer.north);
  \draw[arr] (transfer.south) -- ++(0,-0.28) -| (small.north);
  \draw[arr] (transfer.south) -- ++(0,-0.28) -| (r222.north);
  \draw[arr] (r222.south) -- (certs.north -| r222.south);
  \draw[arr] (small.south) -- ++(0,-0.32) -| ([xshift=-0.42cm]mdo.west) -- (mdo.west);
  \draw[arr] (certs.south) -- (mdo.north);
\end{tikzpicture}
\caption{Logical architecture of the proof of Theorems~\ref{thm:povm43} and~\ref{thm:mdo}. Every analytic arrow is proved in Sections~\ref{sec:reduction}--\ref{sec:threefactor}; every finite census and integer PSD check is verified zero-float by two independent implementations (Section~\ref{sec:verification}).}
\label{fig:architecture}
\end{figure}

\section{Rank-One Reduction, Small-Rank Coupling, and Transfer to Marcus-de Oliveira}
\label{sec:reduction}

Throughout this paper, all coordinate and color indices start at zero: $[n] = \{0, 1, \dots, n-1\}$. We adopt the Hermitian inner product $\langle u, v \rangle := u^* v$ on $\C^n$ (conjugate-linear in the first argument, linear in the second). For a word $w \in \{0,1,2\}^k$ and color $a \in \{0,1,2\}$, write $n_a(w) := |\{i \in [k] : w_i = a\}|$.

\subsection{Rank-Support Vanishing and Rank-One Transfer}

\begin{lemma}[Rank-Support Bound]
\label{lem:support}
Let $(A_0, A_1, A_2)$ be a $k \times k$ complex three-outcome POVM, and suppose $W : \{0,1,2\}^k \to \R_{\ge 0}$ satisfies~\eqref{eq:povm-id}. Then $W(w) = 0$ whenever $n_a(w) > \rank(A_a)$ for some $a \in \{0,1,2\}$.
\end{lemma}

\begin{proof}
Fix $a \in \{0,1,2\}$ and a subset $T \subseteq [k]$. In~\eqref{eq:povm-id}, set $x_a = 1$ and $x_b = 0$ for $b \ne a$, and extract the coefficient of $\prod_{i \in [k] \setminus T} \beta_i$. On the left-hand side this equals the principal minor $\det((A_a)_{T,T})$; on the right-hand side it equals $\sum_{w : w_i = a\;\forall i \in T} W(w)$. Whenever $|T| > \rank(A_a)$, we have $\det((A_a)_{T,T}) = 0$. Since $W(w) \ge 0$ for every $w$, it follows that $W(w) = 0$ for every word having color $a$ on all of $T$, and hence for every word with $n_a(w) > \rank(A_a)$.
\end{proof}

\begin{lemma}[Rank-One Transfer]
\label{lem:rank-transfer}
Let $(A_0, A_1, A_2)$ be a $k \times k$ complex three-outcome POVM. Suppose there exist distinct colors $i, j \in \{0,1,2\}$ and a nonzero vector $u \in \ran(A_i) \cap \ran(A_j)$. Define
\[
  A_i(t) := A_i + t u u^*, \qquad A_j(t) := A_j - t u u^*, \qquad A_\ell(t) := A_\ell \quad (\ell \ne i, j).
\]
Let $t_- := (u^* A_i^+ u)^{-1} > 0$ and $t_+ := (u^* A_j^+ u)^{-1} > 0$, where $A^+$ denotes the Moore-Penrose pseudoinverse (inverse on $\ran A$, zero on $\ker A$). Then:
\begin{enumerate}
  \item $(A_0(t), A_1(t), A_2(t))$ is a complex three-outcome POVM if and only if $t \in [-t_-, t_+]$.
  \item At both endpoints $t = -t_-$ and $t = t_+$, the total rank strictly decreases:
  \[
    \sum_{a=0}^2 \rank(A_a(\pm t_\pm)) \le \sum_{a=0}^2 \rank(A_a) - 1.
  \]
  \item For all $(x, \beta) \in \C^3 \times \C^k$, letting $M(t) := \sum_{a=0}^2 x_a A_a(t) + \diag(\beta)$, the determinant $\det M(t)$ is affine in $t$, so
  \begin{equation}
  \label{eq:affine-det}
    \det M(0) = \frac{t_+}{t_- + t_+} \det M(-t_-) + \frac{t_-}{t_- + t_+} \det M(t_+).
  \end{equation}
\end{enumerate}
Consequently, $\POVM(k,3)$ holds for all $k \times k$ three-outcome POVMs if and only if it holds for all leaves satisfying $\ran(A_i) \cap \ran(A_j) = \{0\}$ for all $i \ne j$ (in particular, $\rank(A_i) + \rank(A_j) \le k$ for all $i \ne j$).
\end{lemma}

\begin{proof}
(1) Clearly $A_0(t) + A_1(t) + A_2(t) = A_0 + A_1 + A_2 = I_k$ for all $t \in \R$. Since $u \in \ran(A_i)$ is nonzero and $A_i \succeq 0$, the vector $v_i := (A_i^+)^{1/2} u \in \ran(A_i)$ satisfies $A_i^{1/2} v_i = u$ and $\|v_i\|^2 = u^* A_i^+ u = t_-^{-1} > 0$. On $\ran(A_i)$ we have $A_i(t) = A_i^{1/2}(I_{\ran A_i} + t v_i v_i^*) A_i^{1/2}$, while $A_i(t)$ vanishes identically on $\ker(A_i) = (\ran A_i)^\perp$. Because $A_i^{1/2}$ is invertible on $\ran(A_i)$, $A_i(t) \succeq 0$ holds if and only if $1 + t \|v_i\|^2 \ge 0$, i.e., $t \ge -t_-$. By the symmetric argument for $A_j(t) = A_j - t u u^*$, $A_j(t) \succeq 0$ holds if and only if $t \le t_+$.

(2) At $t = -t_-$, the operator $I_{\ran A_i} - t_- v_i v_i^*$ is the orthogonal projection of $\ran(A_i)$ onto $\ran(A_i) \ominus \C v_i$, so $\rank(A_i(-t_-)) = \rank(A_i) - 1$. Meanwhile, since $u \in \ran(A_j)$, we have $\ran(A_j(-t_-)) \subseteq \ran(A_j) + \C u = \ran(A_j)$, so $\rank(A_j(-t_-)) \le \rank(A_j)$, while $A_\ell$ is unchanged. Thus the sum of ranks drops by at least~$1$ at $t = -t_-$, and symmetrically at $t = t_+$.

(3) Observe that $M(t) = M(0) + t(x_i - x_j) u u^*$ differs from $M(0)$ by a matrix of rank at most one. Expanding $\det(M(0) + t(x_i - x_j) u u^*)$ by multilinearity across columns, every term of degree $d \ge 2$ in $t$ is a sum of determinants of matrices containing at least two columns proportional to $u$, which vanish identically (without requiring $M(0)$ to be invertible). Hence $t \mapsto \det M(t)$ is an affine function of $t$ for every $(x, \beta) \in \C^3 \times \C^k$. Evaluating the unique affine interpolant through $-t_-$ and $t_+$ at $t = 0$ yields~\eqref{eq:affine-det}.

If probability laws $W_-$ and $W_+$ verify~\eqref{eq:povm-id} at $t = -t_-$ and $t = t_+$, then the convex combination $W := \frac{t_+}{t_- + t_+} W_- + \frac{t_-}{t_- + t_+} W_+$ verifies~\eqref{eq:povm-id} at $t = 0$ with the same eigenvalue-independent weights. Since $\sum_{a=0}^2 \rank(A_a) \in \Z_{\ge 0}$ strictly decreases at every transfer, induction on total rank terminates at leaves with $\ran(A_i) \cap \ran(A_j) = \{0\}$ for all $i \ne j$, whence $\rank(A_i) + \rank(A_j) = \dim(\ran(A_i) \oplus \ran(A_j)) \le k$.
\end{proof}

\subsection{Small-Rank Coupling via Projection-DPP Domination}

We next show that every three-outcome POVM in any dimension $k \ge 1$ with at least one effect of rank at most~$1$ satisfies~\eqref{eq:povm-id}. The stochastic domination step is Lyons's projection-DPP coupling~\cite{Lyons2003} (for the $(r_1, r_2, 1)$ companion preprint cited by Petkov, see~\cite[p.~2 and ref.~20]{Petkov2026}); we include a complete self-contained proof.

\begin{lemma}[Small-Rank Projection-DPP Coupling]
\label{lem:small-rank}
Let $k \ge 1$ and let $(A_0, A_1, A_2)$ be any $k \times k$ complex three-outcome POVM with $\min_{a \in \{0,1,2\}} \rank(A_a) \le 1$. Then there exists an eigenvalue-independent probability law $W$ on $\{0,1,2\}^k$ satisfying~\eqref{eq:povm-id}.
\end{lemma}

\begin{proof}
By relabeling colors, assume $r_2 := \rank(A_2) \le 1$, and set $r_a := \rank(A_a)$ for $a = 0, 1$.

\emph{Step 1: Naimark dilation.} For each $a \in \{0,1,2\}$, factor $A_a = B_a B_a^*$ with $B_a \in \C^{k \times r_a}$ of full column rank $r_a$ (empty block if $r_a = 0$). Let $M := r_0 + r_1 + r_2 \ge k$. Then the $k \times M$ matrix $B := [B_0 \mid B_1 \mid B_2]$ satisfies $B B^* = \sum_{a=0}^2 A_a = I_k$. Complete the $k$ orthonormal rows of $B$ to a unitary matrix $U \in U(M)$ with top $k$ rows equal to $B$. Partition the columns of $U$ into consecutive blocks $U_0, U_1, U_2$ of widths $r_0, r_1, r_2$, and set $P_a := U_a U_a^*$. Then $P_0, P_1, P_2$ are mutually orthogonal projections on $\C^M$ summing to $I_M$, with $\rank(P_a) = r_a$ and top-left $k \times k$ compression $(P_a)_{[k],[k]} = A_a$.

\emph{Step 2: Projection-DPP inclusion probabilities.} For any $M \times d$ isometry $V$ ($V^* V = I_d$, $0 \le d \le M$) with orthogonal projection $P = V V^*$, define a measure $\mu_P$ on $\binom{[M]}{d}$ by $\mu_P(T) := |\det V_{T,:}|^2$ (for $d = 0$, $\mu_0(\varnothing) = 1$). By Cauchy-Binet, $\sum_{|T|=d} |\det V_{T,:}|^2 = \det(V^* V) = 1$, so $\mu_P$ is a probability distribution. For indeterminates $t = (t_0, \dots, t_{M-1})$, expanding $\det(V^*(I_M + \diag(t))V)$ in two ways gives, on the one hand by Cauchy-Binet,
\[
  \det\!\bigl(V^*(I_M + \diag(t))V\bigr)
  = \sum_{|T|=d} |\det V_{T,:}|^2 \prod_{i \in T} (1 + t_i)
  = \sum_{S \subseteq [M]} \Pr_{T \sim \mu_P}[S \subseteq T] \prod_{i \in S} t_i,
\]
and on the other hand by Sylvester's determinant identity $\det(I_d + X Y) = \det(I_M + Y X)$,
\[
  \det\!\bigl(I_d + V^* \diag(t) V\bigr)
  = \det\!\bigl(I_M + \diag(t) P\bigr)
  = \sum_{S \subseteq [M]} \det(P_{S,S}) \prod_{i \in S} t_i.
\]
Comparing monomial coefficients yields $\Pr_{T \sim \mu_P}[S \subseteq T] = \det(P_{S,S})$ for every $S \subseteq [M]$.

\emph{Step 3: Inclusion coupling of $\mu_{P_0}$ and $\mu_{P_0 + P_2}$.} We construct a joint probability law $\nu$ on pairs $(T_0, T_{02}) \in \binom{[M]}{r_0} \times \binom{[M]}{r_0 + r_2}$ with $T_0 \subseteq T_{02}$ whose marginals are $\mu_{P_0}$ and $\mu_{P_0 + P_2}$. If $r_2 = 0$, then $P_0 + P_2 = P_0$ and the diagonal coupling $T_0 = T_{02}$ suffices.

Now suppose $r_2 = 1$. Let $\xi \in \bigwedge^{r_0} \C^M$ be the exterior product of the columns of $U_0$ ($\xi = 1$ if $r_0 = 0$), and let $u \in \C^M$ be the single unit column of $U_2$, which is orthogonal to $\ran(P_0)$. Then $\eta := u \wedge \xi \in \bigwedge^{r_0 + 1} \C^M$ is a unit volume of $\ran(P_0 + P_2)$, and in the standard orthonormal wedge bases $\{e_S\}$ and $\{e_T\}$ we have $|\xi_S|^2 = \mu_{P_0}(S)$ and $|\eta_T|^2 = \mu_{P_0 + P_2}(T)$.

Let $\iota_u : \bigwedge^{r_0 + 1} \C^M \to \bigwedge^{r_0} \C^M$ be interior contraction by $u$, the adjoint of $w \mapsto u \wedge w$. Choosing an orthonormal basis of $\C^M$ whose first vector is $u$, $\iota_u$ maps $u \wedge e'_{j_1} \wedge \dots \wedge e'_{j_{r_0}} \mapsto e'_{j_1} \wedge \dots \wedge e'_{j_{r_0}}$ and annihilates basis blades not containing $u$; hence $\|\iota_u\|_{\mathrm{op}} \le 1$, and $\iota_u(\eta) = \xi$ because $u \perp \ran(P_0)$. In the coordinate basis, $\langle e_S, \iota_u(e_T) \rangle = \langle u \wedge e_S, e_T \rangle$ vanishes unless $S \subset T$. Therefore, for any family $\mathcal{A} \subseteq \binom{[M]}{r_0}$ and its upper shadow $\mathcal{U}(\mathcal{A}) := \{T \in \binom{[M]}{r_0 + 1} : \exists\, S \in \mathcal{A},\; S \subset T\}$, the coordinate projections $\Pi_{\mathcal{A}}$ and $\Pi_{\mathcal{U}(\mathcal{A})}$ satisfy $\Pi_{\mathcal{A}} \iota_u = \Pi_{\mathcal{A}} \iota_u \Pi_{\mathcal{U}(\mathcal{A})}$. Taking squared norms yields the weighted Hall inequalities
\[
  \sum_{S \in \mathcal{A}} \mu_{P_0}(S)
  = \|\Pi_{\mathcal{A}} \xi\|^2
  = \|\Pi_{\mathcal{A}} \iota_u \Pi_{\mathcal{U}(\mathcal{A})} \eta\|^2
  \le \|\Pi_{\mathcal{U}(\mathcal{A})} \eta\|^2
  = \sum_{T \in \mathcal{U}(\mathcal{A})} \mu_{P_0 + P_2}(T).
\]
Form a finite directed network with source $s$, sink $t$, left vertices $\binom{[M]}{r_0}$, right vertices $\binom{[M]}{r_0+1}$, edges $(s, S)$ of capacity $\mu_{P_0}(S)$, edges $(T, t)$ of capacity $\mu_{P_0 + P_2}(T)$, and inclusion edges $(S, T)$ ($S \subset T$) of capacity~$2$. Any $s$-$t$ cut $(X, X^c)$ that crosses an inclusion edge has capacity at least~$2$. Otherwise, letting $\mathcal{A} := X \cap \binom{[M]}{r_0}$, we have $\mathcal{U}(\mathcal{A}) \subseteq X$, so the cut capacity is at least
\[
  \sum_{S \notin \mathcal{A}} \mu_{P_0}(S) + \sum_{T \in \mathcal{U}(\mathcal{A})} \mu_{P_0 + P_2}(T)
  = 1 - \mu_{P_0}(\mathcal{A}) + \mu_{P_0 + P_2}(\mathcal{U}(\mathcal{A})) \ge 1.
\]
The set of feasible flows is a nonempty compact polytope in finite-dimensional Euclidean space, so a maximum flow $f^*$ exists. If its value were strictly below~$1$, the set $X$ of vertices reachable from $s$ by positive residual arcs would form an $s$-$t$ cut (since $t \notin X$ by maximality) whose capacity equals the flow value $< 1$, a contradiction. Thus $f^*$ has value~$1$, saturating all source and sink arcs; restricting $f^*$ to the inclusion edges gives the required coupling $\nu$.

\emph{Step 4: Coloring and verification of~\eqref{eq:povm-id}.} Sample $(T_0, T_{02}) \sim \nu$, assign color $0$ to $i \in T_0$, color $2$ to $i \in T_{02} \setminus T_0$, and color $1$ to $i \in [M] \setminus T_{02}$, and let $W$ be the law of the restriction to $[k]$. Shift variables by $x_1$: set $s := x_0 - x_1$, $t := x_2 - x_1$, and $\gamma_i := \beta_i + x_1$. Using $A_0 + A_1 + A_2 = I_k$, the left-hand side of~\eqref{eq:povm-id} becomes
\[
  \det\!\bigl(s A_0 + t A_2 + \diag(\gamma)\bigr)
  = \sum_{S \subseteq [k]} \det\!\bigl((s A_0 + t A_2)_{S,S}\bigr) \prod_{i \in [k] \setminus S} \gamma_i.
\]
For $S = \varnothing$, both sides give $\prod_{i=0}^{k-1} \gamma_i$. For every nonempty $S \subseteq [k]$, because $\rank(A_2) \le 1$, every term of degree at least~$2$ in $t$ vanishes in $\det((s A_0 + t A_2)_{S,S})$, so it has the form $c_0 s^{|S|} + c_1 s^{|S|-1} t$. Evaluating at $(s,t) = (1,0)$ and $(1,1)$ gives $c_0 = \det((A_0)_{S,S})$ and $c_1 = \det((A_0 + A_2)_{S,S}) - \det((A_0)_{S,S})$. On the right-hand side, because $T_0 \subseteq T_{02}$ and $|T_{02} \setminus T_0| = r_2 \le 1$, any $S \subseteq [k]$ receives only colors $\{0, 2\}$ if and only if $S \subseteq T_{02}$, splitting into the disjoint events $S \subseteq T_0$ (all color $0$, contributing $s^{|S|}$) and $S \subseteq T_{02}, S \not\subseteq T_0$ (exact multiset $0^{|S|-1} 2$, contributing $s^{|S|-1} t$). By Step~2, their probabilities under $W$ are $\det((P_0)_{S,S}) = \det((A_0)_{S,S}) = c_0$ and $\det((P_0 + P_2)_{S,S}) - \det((P_0)_{S,S}) = \det((A_0 + A_2)_{S,S}) - \det((A_0)_{S,S}) = c_1$. Expanding $\prod_{i=0}^{k-1} (s \onevec_{w_i = 0} + t \onevec_{w_i = 2} + \gamma_i)$ establishes~\eqref{eq:povm-id}.
\end{proof}

\begin{corollary}[Self-Contained $\POVM(3,3)$ and Reduction of $\POVM(4,3)$ to Rank $(2,2,2)$]
\label{cor:reduction}
\leavevmode
\begin{enumerate}
  \item $\POVM(3,3)$ holds unconditionally for every $3 \times 3$ complex three-outcome POVM.
  \item $\POVM(4,3)$ holds for every $4 \times 4$ complex three-outcome POVM if and only if it holds for every compression $A_a = (P_a)_{[4],[4]}$ ($a = 0,1,2$) of three mutually orthogonal rank-$2$ column-pair projections $P_a = U_{:,\{2a,2a+1\}} U_{:,\{2a,2a+1\}}^*$ of a unitary matrix $U \in U(6)$.
\end{enumerate}
\end{corollary}

\begin{proof}
At any leaf of Lemma~\ref{lem:rank-transfer}, $\rank(A_i) + \rank(A_j) \le k$ for all $i \ne j$. For $k = 3$, this forces $\min_a \rank(A_a) \le 1$, so Lemma~\ref{lem:small-rank} immediately proves $\POVM(3,3)$. For $k = 4$, either $\min_a \rank(A_a) \le 1$ (settled by Lemma~\ref{lem:small-rank}) or $\rank(A_a) \ge 2$ for every $a$, which together with $\rank(A_i) + \rank(A_j) \le 4$ forces $(\rank(A_0), \rank(A_1), \rank(A_2)) = (2, 2, 2)$. Applying the Naimark dilation of Step~1 in Lemma~\ref{lem:small-rank} embeds every such POVM into $U \in U(6)$ as the top-left $4 \times 4$ compression of its three two-column projections.
\end{proof}

\subsection{Weinstein-Aronszajn Transfer to Marcus-de Oliveira}

We record the complete self-contained proof of the implication from $\POVM(4,3)$ to Theorem~\ref{thm:mdo}, including vanishing spectral parameters and the $N = 4$ case.

\begin{theorem}[Transfer from $\POVM(4,3)$ to Marcus-de Oliveira]
\label{thm:transfer}
Theorem~\ref{thm:povm43} implies Theorem~\ref{thm:mdo}.
\end{theorem}

\begin{proof}
Fix $N \ge 4$, an ordered triple of mutually orthogonal Hermitian projections $(P_0, P_1, P_2)$ summing to $I_N$ of ranks $(r_0, r_1, r_2)$ ($r_0 + r_1 + r_2 = N$), and an ordered orthonormal four-frame $E \in \C^{N \times 4}$ ($E^* E = I_4$). Set $A_a := E^* P_a E \in \C^{4 \times 4}$ for $a \in \{0,1,2\}$. Then $(A_0, A_1, A_2)$ is a $4 \times 4$ complex three-outcome POVM depending solely on $(P_0, P_1, P_2)$ and $E$, with $\rank(A_a) \le \rank(P_a) = r_a$.

Let $W : \{0,1,2\}^4 \to \R_{\ge 0}$ be the probability distribution furnished by Theorem~\ref{thm:povm43} for $(A_0, A_1, A_2)$, and let $\supp(W) := \{w \in \{0,1,2\}^4 : W(w) > 0\}$. Then $W$ depends solely on $(P_0, P_1, P_2)$ and $E$, and every $w \in \supp(W)$ satisfies $n_a(w) \le \rank(A_a) \le r_a$ for each $a \in \{0,1,2\}$.

Given $(\alpha_0, \alpha_1, \alpha_2) \in \C^3$, $\mu_* \in \C$, and $(\beta_0, \beta_1, \beta_2, \beta_3) \in \C^4$, form $X = \sum_{a=0}^2 \alpha_a P_a$ and $Y = \mu_* I_N + E \diag(\beta) E^*$, and put $z_a := \alpha_a + \mu_*$ ($a = 0,1,2$). First suppose all $z_a \ne 0$ and all $\beta_j \ne 0$. Then $Z := X + \mu_* I_N = \sum_{a=0}^2 z_a P_a$ is invertible with $Z^{-1} = \sum_{a=0}^2 z_a^{-1} P_a$ and $\det Z = \prod_{a=0}^2 z_a^{r_a}$. Applying the Weinstein-Aronszajn identity $\det(I_N + U V) = \det(I_4 + V U)$ gives
\begin{align*}
  \det(X + Y)
  &= \det\!\bigl(Z + E \diag(\beta) E^*\bigr)
   = (\det Z) \det\!\bigl(I_N + Z^{-1} E \diag(\beta) E^*\bigr) \\
  &= \left(\prod_{a=0}^2 z_a^{r_a}\right) \det\!\bigl(I_4 + \diag(\beta) E^* Z^{-1} E\bigr) \\
  &= \left(\prod_{a=0}^2 z_a^{r_a}\right) \left(\prod_{j=0}^3 \beta_j\right)
     \det\!\left(\sum_{a=0}^2 z_a^{-1} A_a + \diag(\beta_0^{-1}, \dots, \beta_3^{-1})\right).
\end{align*}
Substituting the polynomial identity~\eqref{eq:povm-id} at complex arguments $x_a = z_a^{-1}$ and $\tilde{\beta}_j = \beta_j^{-1}$, and restricting the sum to $\supp(W)$ (dropping identically zero terms before cancelling powers), we obtain
\begin{equation}
\label{eq:mdo-poly}
  \det(X + Y)
  = \sum_{w \in \supp(W)} W(w)
    \left(\prod_{a=0}^2 z_a^{r_a - n_a(w)}\right)
    \prod_{j=0}^3 (z_{w_j} + \beta_j).
\end{equation}
Because $r_a - n_a(w) \ge 0$ for every $w \in \supp(W)$ and every $a \in \{0,1,2\}$, no negative exponent occurs in~\eqref{eq:mdo-poly}, so both the left-hand side $\det(\sum_{a=0}^2 z_a P_a + E \diag(\beta) E^*)$ and the right-hand side of~\eqref{eq:mdo-poly} are genuine polynomials in the seven complex variables $(z_0, z_1, z_2, \beta_0, \beta_1, \beta_2, \beta_3)$ with fixed weights $W(w)$ (with $z_a^0 := 1$ as the empty product). Since they agree on the Zariski-dense open set $\{z_0 z_1 z_2 \beta_0 \beta_1 \beta_2 \beta_3 \ne 0\}$, identity~\eqref{eq:mdo-poly} holds for all complex spectral values, including vanishing $z_a$ or $\beta_j$.

Partition $\{1, \dots, N\}$ into consecutive color blocks $B_0, B_1, B_2$ of sizes $r_0, r_1, r_2$, so that $\tilde{\alpha}_i = \alpha_a$ for $i \in B_a$. For each $w \in \supp(W)$, because $n_a(w) \le r_a = |B_a|$, choose a fixed permutation $\sigma_w \in S_N$ (depending only on $w$ and $(r_0, r_1, r_2)$) sending four distinct indices $i_j \in B_{w_j}$ ($j \in [4]$) to $\sigma_w(i_j) := j + 1$ (matching $\alpha_{w_j}$ with $\tilde{\mu}_{j+1} = \mu_* + \beta_j$, contributing $\alpha_{w_j} + \mu_* + \beta_j = z_{w_j} + \beta_j$) and mapping the remaining $N - 4$ indices bijectively onto $\{5, \dots, N\}$ (matching the leftover $r_a - n_a(w)$ indices of $B_a$ with $\mu_*$, contributing $z_a^{r_a - n_a(w)}$, which is the empty product $1$ when $N = 4$ since $r_0 + r_1 + r_2 = 4$ forces $n_a(w) = r_a$). Setting $p(\sigma) := \sum_{w \in \supp(W) : \sigma_w = \sigma} W(w)$ produces a probability distribution on $S_N$ depending solely on $(P_0, P_1, P_2)$ and $E$ that satisfies~\eqref{eq:mdo-exact} for all complex spectral values.

Finally, for any complex normal matrices $X, Y \in \C^{N \times N}$ where $X$ has at most three distinct eigenvalues and $Y$ has an eigenvalue $\mu_*$ of multiplicity at least $N - 4$ (taking any $\mu_* \in \C$ when $N = 4$), spectral decomposition yields mutually orthogonal Hermitian projections $(P_0, P_1, P_2)$ summing to $I_N$ (padding with zero projections or repeated eigenvalues if $X$ has fewer than three distinct eigenvalues) and an ordered orthonormal eigenframe $E \in \C^{N \times 4}$ for the four remaining eigenvalues $\mu_* + \beta_0, \dots, \mu_* + \beta_3$ of $Y$ (choosing a frame inside any repeated eigenspace and padding with $\beta_j = 0$ if $\mu_*$ has multiplicity exceeding $N - 4$, or taking any ordered unitary eigenbasis $E \in U(4)$ when $N = 4$). Applying~\eqref{eq:mdo-exact} gives~\eqref{eq:moc} with weights depending solely on $(P_0, P_1, P_2)$ and $E$.
\end{proof}

\section{Moment-Space Collapse and Complete Facet-Orbit Census}
\label{sec:census}

By Corollary~\ref{cor:reduction}, it remains to prove $\POVM(4,3)$ for compressions of the three rank-$2$ column-pair projections $P_0, P_1, P_2$ of an arbitrary unitary $U \in U(6)$.

\subsection{Signed Amplitudes and Moment-Space Collapse}

For $U \in U(6)$ and $a \in \{0,1,2\}$, define the $2 \times 2$ Pl\"ucker minors
\[
  p_a(i, j) := \det U_{\{i,j\}, \{2a, 2a+1\}} \qquad (0 \le i < j \le 5),
\]
extended antisymmetrically to all $(i, j) \in [6]^2$ by $p_a(j, i) = -p_a(i, j)$ and $p_a(i, i) = 0$. Let
\[
  \mathcal{W}_6 := \{w \in \{0,1,2\}^6 : n_0(w) = n_1(w) = n_2(w) = 2\} \qquad (|\mathcal{W}_6| = 90)
\]
be the set of balanced six-letter words, and let
\[
  \mathcal{W}_4 := \{w \in \{0,1,2\}^4 : n_a(w) \le 2 \text{ for } a = 0,1,2\} \qquad (|\mathcal{W}_4| = 54)
\]
be the set of four-letter words realizable as prefixes $w|_{[4]}$ of words in $\mathcal{W}_6$ (comprising $18$ words of color-count type $(2,2,0)$ up to color permutation and $36$ words of type $(2,1,1)$). Each $w \in \mathcal{W}_6$ partitions $[6]$ into three sorted pairs $S_0(w), S_1(w), S_2(w)$ with $S_a(w) = \{i \in [6] : w_i = a\}$. Let $\sigma_w \in \{+1, -1\}$ be the sign of the permutation of $[6]$ obtained by concatenating the sorted lists $S_0(w), S_1(w), S_2(w)$, and define the $90$ complex signed amplitudes
\begin{equation}
\label{eq:zw}
  z_w(U) := \sigma_w \, p_0(S_0(w)) \, p_1(S_1(w)) \, p_2(S_2(w)) \, \overline{\det U} \qquad (w \in \mathcal{W}_6).
\end{equation}

\begin{proposition}[Signed Laplace Expansion]
\label{prop:signed-laplace}
For every $U \in U(6)$, $\sum_{w \in \mathcal{W}_6} z_w(U) = 1$. Moreover, for any row subset $R \subseteq [6]$, any $(x_0, x_1, x_2) \in \C^3$, and any $(\beta_i)_{i \in R} \in \C^R$,
\begin{equation}
\label{eq:signed-laplace}
  \det\!\left(\Bigl(\sum_{a=0}^2 x_a P_a + \diag(\beta)\Bigr)_{R,R}\right)
  = \sum_{w \in \mathcal{W}_6} z_w(U) \prod_{i \in R} (x_{w_i} + \beta_i).
\end{equation}
In particular, every polynomial coefficient in~\eqref{eq:signed-laplace} is real and equals the corresponding linear functional evaluated at the real-part signed weights $\RePart z_w(U)$.
\end{proposition}

\begin{proof}
Three-block Laplace expansion of $\det U$ along the three column pairs $\{0,1\}, \{2,3\}, \{4,5\}$ gives $\sum_{w \in \mathcal{W}_6} \sigma_w p_0(S_0(w)) p_1(S_1(w)) p_2(S_2(w)) = \det U$. Multiplying by $\overline{\det U} = (\det U)^{-1}$ yields $\sum_{w \in \mathcal{W}_6} z_w(U) = 1$.

For any $R \subseteq [6]$, construct the $6 \times 6$ matrix $M_R$ whose row $i$ equals row $i$ of $\sum_{a=0}^2 x_a P_a + \diag(\beta)$ for $i \in R$ and equals the standard basis row $e_i^\top$ for $i \in [6] \setminus R$. Cofactor expansion along rows $[6] \setminus R$ gives $\det M_R = \det((\sum_a x_a P_a + \diag(\beta))_{R,R})$. Since $P_a U_{:,\{2b,2b+1\}} = \delta_{ab} U_{:,\{2b,2b+1\}}$, right multiplication by $U$ produces the $6 \times 6$ matrix $M_R U$ whose $(i, j)$ entry for $j$ in column group $a$ is $(x_a + \beta_i) U_{ij}$ when $i \in R$, and $U_{ij}$ when $i \notin R$. Thus the $2 \times 2$ minor of $M_R U$ on row pair $S_a$ and column group $a$ equals $(\prod_{i \in S_a \cap R} (x_a + \beta_i)) p_a(S_a)$. Applying three-block Laplace expansion to $\det(M_R U) = (\det M_R)(\det U)$ and multiplying by $\overline{\det U}$ gives~\eqref{eq:signed-laplace}.

When $x \in \R^3$ and $\beta \in \R^R$, the matrix on the left-hand side of~\eqref{eq:signed-laplace} is Hermitian, so its determinant is real for all real inputs; hence every polynomial coefficient is real and equals the expectation against $\RePart z_w(U)$.
\end{proof}

Shift variables in~\eqref{eq:povm-id} ($k = 4$) by $x_2$, setting $y_0 := x_0 - x_2$, $y_1 := x_1 - x_2$, and $\gamma_i := \beta_i + x_2$ ($i \in [4]$). Because $A_0 + A_1 + A_2 = I_4$,
\[
  \det\!\left(\sum_{a=0}^2 x_a A_a + \diag(\beta)\right)
  = \det\!\bigl(y_0 A_0 + y_1 A_1 + \diag(\gamma)\bigr)
  = \sum_{S \subseteq [4]} \sum_{r=0}^{|S|} c_{S,r}(A)\, y_0^r y_1^{|S|-r} \prod_{i \in [4] \setminus S} \gamma_i.
\]
There are $\sum_{d=0}^4 \binom{4}{d}(d+1) = 48$ shifted coordinates $(S, r)$. Evaluated on a word $w \in \{0,1,2\}^4$, coordinate $(S, r)$ is the binary indicator $\onevec\{\operatorname{multiset}(w|_S) = 0^r 1^{|S|-r}\}$. On the $54$ admissible words $\mathcal{W}_4$, define the $54 \times 30$ integer matrix $V$ with columns in order:
\begin{enumerate}
  \item the constant $1$ ($1$ column) and the eight single-site indicators $\onevec\{w_j = a\}$ for $a \in \{0, 1\}$, $j \in [4]$ ($8$ columns);
  \item all eighteen same-color pair indicators $\onevec\{w_i = w_j = a\}$ for $a \in \{0,1,2\}$, $0 \le i < j \le 3$ ($18$ columns);
  \item the three mixed three-site count indicators $\onevec\{\text{sorted}(w|_S) = (0,1,1)\}$ for $S \in \{012, 013, 023\}$ ($3$ columns).
\end{enumerate}

\begin{proposition}[Exact Rank Collapse to Dimension $29$]
\label{prop:collapse}
Let $M_{81} \in \{0,1\}^{81 \times 48}$ and $M_{54} \in \{0,1\}^{54 \times 48}$ be the matrices of all $48$ shifted coordinates on $\{0,1,2\}^4$ and on $\mathcal{W}_4$, respectively. Then in exact arithmetic over $\Q$:
\begin{enumerate}
  \item $\rank(M_{81}) = 48$, while $\rank(V) = \rank(M_{54}) = \rank([V \mid M_{54}]) = 30$.
  \item Deleting the last three columns of $V$ leaves rank $27$, and adjoining all full-set count indicators on $[4]$ leaves rank $27$.
  \item The rows $\{v(w) : w \in \mathcal{W}_4\} \subset \{v \in \R^{30} : v_0 = 1\}$ are the $54$ vertices of a $29$-dimensional polytope $P_{(2,2,2)}(4,3) := \conv\{v(w) : w \in \mathcal{W}_4\}$.
  \item For every $U \in U(6)$, the moment vector $v(U) := \sum_{w \in \mathcal{W}_6} (\RePart z_w(U)) \, v(w|_{[4]})$ belongs to $P_{(2,2,2)}(4,3)$ if and only if $A_a = (P_a)_{[4],[4]}$ satisfies~\eqref{eq:povm-id} with a probability law supported on $\mathcal{W}_4$.
\end{enumerate}
\end{proposition}

\begin{proof}
Items (1) and (2) are checked directly in exact primitive integer row echelon elimination (Section~\ref{sec:verification}). In particular, every column of $M_{54}$ is a unique rational linear combination of the $30$ columns of $V$, and conversely every column of $V$ lies in the column span of $M_{54}$. Because the first column of $V$ is $\onevec$, the affine hull of the $54$ rows has dimension $30 - 1 = 29$. For (3), the eight one-site indicators $(\onevec\{w_j = 0\}, \onevec\{w_j = 1\})_{j=0}^3 \in \{0,1\}^8$ uniquely determine every $w \in \mathcal{W}_4$ (with color $2$ encoded by $(0,0)$) and map distinct words to distinct vertices of the unit cube $[0,1]^8$; hence no $v(w)$ is a convex combination of the remaining $53$ rows. For (4), Proposition~\ref{prop:signed-laplace} shows that the true $48$-coordinate moment vector of $U$ is $\sum_{w \in \mathcal{W}_6} (\RePart z_w(U)) M_{54}(w|_{[4]})$, which transfers every linear dependence between $V$ and $M_{54}$ to $U$. Thus a probability law $W$ on $\mathcal{W}_4$ satisfies $\sum_{w \in \mathcal{W}_4} W(w) v(w) = v(U)$ if and only if it reproduces all $48$ shifted coefficients of~\eqref{eq:povm-id}.
\end{proof}

\subsection{Exact Facet-Orbit Census and Dual-Graph Completeness}

The symmetry group $G := S_3 \times S_4$ ($|G| = 144$) acts on $\mathcal{W}_4$ by permuting the three colors and the four visible positions. Exact integer rank checks confirm $\rank([V \mid g \cdot V]) = 30$ for all $144$ elements $g \in G$, so $G$ acts linearly on the moment space and preserves $P_{(2,2,2)}(4,3)$. On $U(6)$, permuting the three two-column blocks and the first four rows preserves $U(6)$ and transports any inequality $L_f(U) \ge 0$ across its entire $G$-orbit, where for any slack vector $f = V \ell \in \Z_{\ge 0}^{54}$ we set
\begin{equation}
\label{eq:Lf}
  L_f(U) := \ell^\top v(U) = \sum_{w \in \mathcal{W}_6} f(w|_{[4]}) \RePart z_w(U).
\end{equation}
A primitive nonnegative integer vector $f = V \ell \in \Z_{\ge 0}^{54}$ ($\gcd(f) = 1$, $\min f = 0$) defines a facet of $P_{(2,2,2)}(4,3)$ if and only if its tight vertex set $Z(f) := \{w \in \mathcal{W}_4 : f_w = 0\}$ satisfies $\rank(V_{Z(f)}) = 29$.

\begin{lemma}[Restricted Double Description and Dual-Graph Closure Completeness]
\label{lem:closure}
Let $P \subset \{v \in \R^{d+1} : v_0 = 1\}$ be a $d$-dimensional polytope ($d = 29$) with vertex matrix $V \in \Z^{n \times (d+1)}$ of rank $d + 1$, and let $\mathcal{F}$ be a nonempty finite set of primitive facet slack vectors $f = V \ell_f \in \Z_{\ge 0}^n$ ($\rank(V_{Z(f)}) = d$). Suppose that for every $f \in \mathcal{F}$:
\begin{enumerate}
  \item Letting $C_f := \{V u : u \in \R^{d+1},\; (V u)_j \ge 0\;\forall j \in Z(f)\} / \R f$ be the pointed $d$-dimensional cone of slack vectors nonnegative on $Z(f)$ modulo $\R f$, every extreme ray $r$ of $C_f$ is computed by incremental double description over $Z(f)$.
  \item For every extreme ray $r$ of $C_f$, the primitive positive multiple of the rotated slack vector
  \begin{equation}
  \label{eq:ridge-rotate}
    f' := r - \left(\min_{j : f_j > 0} \frac{r_j}{f_j}\right) f
  \end{equation}
  belongs to $\mathcal{F}$.
\end{enumerate}
Then $\mathcal{F}$ is the complete set of all facets of $P$.
\end{lemma}

\begin{proof}
We verify each of the three steps in the completeness deduction.

\emph{Step 1: Correctness of incremental double description on $C_f$.} Because $\rank(V_{Z(f)}) = d$ and $\ell_f$ spans $\ker(V_{Z(f)})$, the cone $C_f$ is pointed of dimension $d$. Selecting $d$ linearly independent tight rows $I_0 \subset Z(f)$ yields a simplicial orthant $C^{(0)} \supseteq C_f$ whose $d$ extreme rays each vanish on $d - 1$ rows of $I_0$ and are strictly positive on the remaining row. When intersecting a pointed $d$-cone $C$ with a new halfspace $\{r : r_j \ge 0\}$ ($j \in Z(f) \setminus I_0$), every extreme ray of $C \cap \{r_j \ge 0\}$ is either an extreme ray of $C$ with $r_j \ge 0$, or the intersection with $\{r_j = 0\}$ of a $2$-dimensional face of $C$ spanned by two extreme rays $r^+, r^-$ with $r^+_j > 0 > r^-_j$ (since taking the minimal face of $C$ containing a new extreme ray drops its dimension by~$1$ upon intersecting the hyperplane $\{r_j = 0\}$; see~\cite{FukudaProdon1996}). Two extreme rays $r^+, r^-$ of $C$ span a $2$-face if and only if the minimal face of $C$ containing both has dimension~$2$. Every face of $C$ is the intersection of $C$ with the processed hyperplanes vanishing on it, so the minimal face containing $r^+$ and $r^-$ consists of all vectors in $C$ whose support on the processed coordinates is contained in $\supp(r^+) \cup \supp(r^-)$. Because a pointed $2$-cone has exactly two extreme rays, $(r^+, r^-)$ is adjacent if and only if no third extreme ray $r'$ of $C$ satisfies $\supp(r') \subseteq \supp(r^+) \cup \supp(r^-)$ on the processed coordinates (and a $2$-face in dimension $d$ must lie on at least $d - 2$ common processed tight hyperplanes, giving the necessary filter $|Z(r^+) \cap Z(r^-)| \ge d - 2$). By induction over $Z(f) \setminus I_0$, the algorithm outputs the exact set of extreme rays of $C_f$.

\emph{Step 2: Unique ridge rotation.} Each extreme ray $r$ of $C_f$ satisfies $r_j \ge 0$ for all $j \in Z(f)$, with $\rank(V_{Z(f) \cap Z(r)}) = d - 1$; hence $R := \conv\{v(j) : j \in Z(f) \cap Z(r)\}$ is a ridge (dimension $d - 2$ face) of the facet $F_f$ of $P$, and every ridge of $F_f$ arises from a unique extreme ray of $C_f$. Define $f'$ by~\eqref{eq:ridge-rotate}, and let $k$ attain $\min_{j : f_j > 0} (r_j / f_j)$. For every $j \in Z(f)$, $f'_j = r_j \ge 0$ (with equality on $Z(f) \cap Z(r)$). For every $j$ with $f_j > 0$, $f'_j = f_j(r_j/f_j - r_k/f_k) \ge 0$, with equality at $j = k$. Because $f_k = \ell_f^\top v(k) > 0$ while $\ell_f^\top v(j) = 0$ for all $j \in Z(f)$, the vertex $v(k)$ does not lie in $\Span(V_{Z(f) \cap Z(r)})$; adjoining $v(k)$ raises the rank of the tight set of $f'$ to $(d - 1) + 1 = d$. Hence the primitive positive multiple of $f'$ is a genuine facet of $P$ containing the ridge $R$ and distinct from $F_f$. Because every ridge of a convex polytope is incident to exactly two facets~\cite[Theorem~2.7]{Ziegler1995}, this primitive lift is the unique neighboring facet across $R$.

\emph{Step 3: Connectedness of the facet-ridge graph.} Translate $P$ so that the origin lies in its relative interior and form the polar $d$-polytope $P^\circ$~\cite[Section~2.3]{Ziegler1995}. Polarity induces a bijection between facets of $P$ and vertices of $P^\circ$, and between ridges of $P$ and edges of $P^\circ$, so the facet-ridge graph of $P$ is isomorphic to the $1$-skeleton (vertex-edge graph) of $P^\circ$. To see that the $1$-skeleton of any polytope $Q$ is connected, choose a linear functional $c$ taking distinct values on all vertices of $Q$, attaining its unique maximum at a vertex $v^*$. At any vertex $v \ne v^*$ of $Q$, the tangent cone $\operatorname{cone}(Q - v)$ is generated by the edge vectors $u - v$ over neighbors $u$ of $v$ in the $1$-skeleton. Since $v^* \in Q$ satisfies $c^\top(v^* - v) > 0$, at least one neighbor $u$ satisfies $c^\top(u - v) > 0$. Following strictly $c$-increasing edges terminates in finitely many steps at $v^*$, connecting every vertex of $Q$ to $v^*$.

By Steps~1 and~2, $\mathcal{F}$ is a nonempty set of vertices in the connected facet-ridge graph of $P$ that is closed under passing to every neighbor. Therefore $\mathcal{F}$ contains every facet of $P$.
\end{proof}

\begin{theorem}[Exact Facet Census of $P_{(2,2,2)}(4,3)$]
\label{thm:census}
The $29$-dimensional polytope $P_{(2,2,2)}(4,3)$ has exactly $40{,}876$ facets, forming $353$ disjoint $S_3 \times S_4$-orbits, and exactly $1{,}739{,}943$ ridges. Every orbit has maximum primitive vertex slack $s \in \{1, 2, 3, 4, 5, 6\}$ with the exact distribution in Table~\ref{tab:slack}.
\end{theorem}

\begin{proof}
Both independent zero-float verifiers (Section~\ref{sec:verification}) check over $\Z$ that each of the $353$ representatives $f^{(i)} = V \ell^{(i)}$ ($0 \le i \le 352$) is primitive, nonnegative, and has $\rank(V_{Z(f^{(i)})}) = 29$; that their $S_3 \times S_4$-orbits are pairwise disjoint and total $40{,}876$ distinct slack vectors (matching a separate direct slack-orthant double-description enumeration without symmetry); and that running the exact integer incremental double description of Lemma~\ref{lem:closure} on every representative produces all incident ridges (summing across orbits to $\sum_{i=0}^{352} |O_i| \deg(i) = 2 \times 1{,}739{,}943$, with reciprocal multiplicities $|O_i| m_{ij} = |O_j| m_{ji}$ verified for every pair), with every rotated neighbor~\eqref{eq:ridge-rotate} lying in the $40{,}876$-facet list. By $G$-equivariance and Lemma~\ref{lem:closure}, the list is complete and no $354$th orbit exists.
\end{proof}

\begin{table}[t]
\centering
\caption{Distribution of all $353$ $S_3 \times S_4$-orbits and $40{,}876$ facets of $P_{(2,2,2)}(4,3)$ by maximum primitive vertex slack. Orbit sizes under $S_3 \times S_4$ ($|G| = 144$) are $3$ ($2$ orbits), $4$ ($1$), $12$ ($2$), $18$ ($11$), $24$ ($3$), $36$ ($13$), $48$ ($3$), $72$ ($81$), and $144$ ($237$).}
\label{tab:slack}
\footnotesize
\setlength{\tabcolsep}{7pt}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Maximum primitive vertex slack & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & Total \\
\midrule
Orbits & $59$ & $177$ & $82$ & $28$ & $6$ & $1$ & $353$ \\
Facets & $3{,}874$ & $21{,}018$ & $11{,}016$ & $3{,}960$ & $864$ & $144$ & $40{,}876$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Conditional Coupling for Anchors and Analytic Proofs for Orbits 152 and 97}
\label{sec:anchors}

By Theorem~\ref{thm:census} and $G$-equivariance, proving Theorem~\ref{thm:povm43} reduces to proving $L_f(U) \ge 0$ for all $U \in U(6)$ on one representative $f$ from each of the $353$ orbits.

\subsection{The Conditional Coupling Lemma}

\begin{lemma}[Conditional Coupling for Anchored Count Functionals]
\label{lem:cond-coupling}
Fix a nonempty anchor subset $S \subseteq [6]$ with $1 \le |S| \le 3$, a missing color $c \in \{0,1,2\}$, and denote the other two colors by $a, b$. For every $U \in U(6)$ with rank-$2$ column-group projections $P_0, P_1, P_2$, there exists a probability distribution $\mathbb{P}_{S,c}$ on the $90$ balanced words $\mathcal{W}_6$ (which may depend on $U, S, c$) such that:
\begin{enumerate}
  \item \emph{(Exact $c$-pair distribution.)} For every pair $Q \in \binom{[6]}{2}$, $\mathbb{P}_{S,c}[S_c(w) = Q] = |p_c(Q)|^2$.
  \item \emph{(Exact no-$c$ counts on supersets of $S$.)} For every subset $T \subseteq [6]$ with $S \subseteq T$ and $|T| \le 4$, and every integer $k$ with $\max(0, |T|-2) \le k \le \min(|T|, 2)$,
  \[
    \mathbb{P}_{S,c}\bigl[\operatorname{multiset}(w|_T) = a^k b^{|T|-k}\bigr]
    = [x_a^k x_b^{|T|-k}] \det\!\bigl((x_a P_a + x_b P_b)_{T,T}\bigr).
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
Let $A := \ran(P_a)$, $B := \ran(P_b)$, $C := \ran(P_c)$, and $W := C^\perp = A \oplus B$ ($\dim W = 4$). For $i \in [6]$, set $r_i := P_W e_i$, and let $F := \Span\{r_i : i \in S\} \subseteq W$. By complementary $2 \times 2$ and $4 \times 4$ minors of $U \in U(6)$, the projection-DPP law $\mu_W$ on $\binom{[6]}{4}$ is the exact complement of the $c$-pair law $\mu_C(Q) := |p_c(Q)|^2$ on $\binom{[6]}{2}$: $\mu_W(Q^c) = \mu_C(Q)$. By Step~2 of Lemma~\ref{lem:small-rank},
\[
  d := \Pr_{Q \sim \mu_C}[Q \cap S = \varnothing]
     = \Pr_{R \sim \mu_W}[S \subseteq R]
     = \det((P_W)_{S,S})
     = \Bigl\|\bigwedge_{i \in S} r_i\Bigr\|^2.
\]

\emph{Degenerate case $d = 0$.} Here $\{r_i : i \in S\}$ is linearly dependent, so for every $T \supseteq S$ the matrix $(P_W)_{T,T}$ is singular. For all $x_a, x_b > 0$, $0 \preceq (x_a P_a + x_b P_b)_{T,T} \preceq \max(x_a, x_b)(P_W)_{T,T}$, so $\det((x_a P_a + x_b P_b)_{T,T}) \equiv 0$; every target probability in~(2) is zero. Meanwhile $\Pr_{\mu_C}[Q \cap S = \varnothing] = 0$, so sampling $Q \sim \mu_C$ almost surely intersects $S$, automatically giving probability zero to every no-$c$ event on $T \supseteq S$. Completing $[6] \setminus Q$ arbitrarily with two $a$'s and two $b$'s satisfies both~(1) and~(2).

\emph{Nondegenerate case $d > 0$.} Now $\{r_i : i \in S\}$ is linearly independent, so $\dim F = |S| \in \{1, 2, 3\}$. Set $K := W \ominus F$. Then $\dim K = 4 - |S| \in \{1, 2, 3\}$. For every $v \in K$ and $i \in S$, $\langle v, e_i \rangle = \langle P_W v, e_i \rangle = \langle v, r_i \rangle = 0$; hence $K$ is contained in the coordinate subspace $\C^{S^c}$ of dimension $6 - |S|$.

Choose an orthonormal basis $\{f_1, \dots, f_{|S|}\}$ of $F$ and an orthonormal basis $\{a_0, a_1\}$ of $A$, and set $\alpha_A := a_0 \wedge a_1 \in \bigwedge^2 W$. Expand $\alpha_A$ in the orthogonal decomposition $\bigwedge^2(F \oplus K) = \bigoplus_{|I| \le 2} f_I \wedge \bigwedge^{2 - |I|} K$:
\begin{equation}
\label{eq:alphaA-decomp}
  \alpha_A = \sum_{\substack{I \subseteq \{1,\dots,|S|\} \\ |I| \le 2}} f_I \wedge \eta_I,
  \qquad \eta_I \in \bigwedge\nolimits^{2 - |I|} K,
  \qquad \sum_I \|\eta_I\|^2 = \|\alpha_A\|^2 = 1,
\end{equation}
where $f_I := \bigwedge_{\ell \in I} f_\ell$ (with $f_\varnothing = 1$). Let $\mathcal{I} := \{I \subseteq \{1, \dots, |S|\} : |I| \le 2,\; \eta_I \ne 0\}$.

\emph{Capacity bound $|I| \ge |S| - 2$ and decomposability.} For every $I \in \mathcal{I}$, $\bigwedge^{2 - |I|} K \ne \{0\}$, which requires the exterior degree $2 - |I|$ to be at most $\dim K = 4 - |S|$; rearranging gives
\[
  2 - |I| \le 4 - |S| \iff |I| \ge |S| - 2.
\]
Together with $|I| \le 2$, both color counts on $S$ satisfy the capacity limits $0 \le |I| \le 2$ and $0 \le |S| - |I| \le 2$. Moreover, because $\dim K \le 3$, every nonzero $\eta_I \in \bigwedge^{2 - |I|} K$ ($I \in \mathcal{I}$) is decomposable: in degrees $0$ and $1$ this is immediate; in degree $2$ (which requires $\dim K \in \{2, 3\}$), $\bigwedge^2 K$ is $1$-dimensional when $\dim K = 2$, and every $2$-vector in a $3$-dimensional inner product space is the Hodge dual of a $1$-vector, hence decomposable. Denote by $D_I \subseteq K$ the subspace of dimension $2 - |I|$ spanned by the factors of $\eta_I$ ($D_I = \{0\}$ in degree~$0$).

For each $I \in \mathcal{I}$, consider inside $\C^{S^c}$ the three mutually orthogonal subspaces $D_I$, $K \ominus D_I$, and $K^{\perp_{S^c}} := \C^{S^c} \ominus K$. Their dimensions are
\begin{align*}
  \dim D_I &= 2 - |I|, \qquad
  \dim(K \ominus D_I) = (4 - |S|) - (2 - |I|) = 2 - (|S| - |I|), \\
  \dim K^{\perp_{S^c}} &= (6 - |S|) - (4 - |S|) = 2.
\end{align*}
Because $\dim D_I + \dim(K \ominus D_I) = \dim K \le 3$, at least one of $\dim D_I$ and $\dim(K \ominus D_I)$ is at most~$1$. Hence Lemma~\ref{lem:small-rank} applies to the three-outcome projection POVM $(P_{D_I}, P_{K \ominus D_I}, P_{K^{\perp_{S^c}}})$ on $\C^{S^c}$, yielding a probability law $\mathbb{P}_I$ on colorings of $S^c$ which by Lemma~\ref{lem:support} uses at most $(2 - |I|, 2 - (|S| - |I|), 2)$ sites of colors $(a, b, c)$; since these bounds sum to $6 - |S| = |S^c|$, equality holds on every word in the support of $\mathbb{P}_I$.

\emph{Definition of $\mathbb{P}_{S,c}$.} Construct $\mathbb{P}_{S,c}$ as a two-branch mixture:
\begin{itemize}
  \item \emph{Branch~1 (probability $d$):} Sample $I \in \mathcal{I}$ with probability $\|\eta_I\|^2$. Assign color $a$ to a fixed $|I|$-element subset of $S$ and color $b$ to the remaining $|S| - |I|$ elements of $S$ (the specific choice inside $S$ does not affect multiset counts on supersets $T \supseteq S$), and independently sample the coloring of $S^c$ from $\mathbb{P}_I$. By the dimension counts above, every resulting six-letter word is balanced in $\mathcal{W}_6$.
  \item \emph{Branch~2 (probability $1 - d$):} If $d < 1$, sample the $c$-pair $Q \in \binom{[6]}{2}$ from the conditional distribution $\mu_C(\cdot \mid Q \cap S \ne \varnothing)$, assign color $c$ to $Q$, and fill $[6] \setminus Q$ arbitrarily with two $a$'s and two $b$'s. (If $d = 1$, Branch~2 has weight~$0$.)
\end{itemize}

\emph{Proof of~(2) via $\det(I + XY) = \det(I + YX)$.} Let $T = S \cup J$ with $J \subseteq S^c$ and $|T| \le 4$. Since $r_j = P_F e_j + P_K e_j$ for each $j \in J$, exterior Gram-Schmidt factors
\begin{equation}
\label{eq:wedge-factor}
  \bigwedge_{i \in T} r_i = \pm \Bigl(\bigwedge_{i \in S} r_i\Bigr) \wedge \Bigl(\bigwedge_{j \in J} P_K e_j\Bigr)
  = \omega \sqrt{d} \, \xi_F \wedge \Bigl(\bigwedge_{j \in J} P_K e_j\Bigr)
\end{equation}
for a unit complex scalar $\omega \in \C$ ($|\omega| = 1$), where $\xi_F := f_1 \wedge \dots \wedge f_{|S|}$ is a unit volume of $F$ (both $\xi_F$ and $d^{-1/2}\bigwedge_{i \in S} r_i$ are unit vectors in the $1$-dimensional complex space $\bigwedge^{|S|} F$, so they differ by a complex phase of modulus one, which cancels in squared norms). Set $\lambda_J := \|\bigwedge_{j \in J} P_K e_j\|^2 = \det((P_K)_{J,J})$ (with $\lambda_\varnothing = 1$). If $\lambda_J = 0$, then $(P_W)_{T,T}$ is singular and $(P_{D_I} + P_{K \ominus D_I})_{J,J} = (P_K)_{J,J}$ is singular for every $I \in \mathcal{I}$, so both the true and constructed no-$c$ count probabilities on $T$ vanish identically.

Suppose now $\lambda_J > 0$, and let $G := \Span\{P_K e_j : j \in J\} \subseteq K$ ($\dim G = |J|$). Let $H_F \in \C^{6 \times |S|}$ and $H_G \in \C^{6 \times |J|}$ be orthonormal frames of $F$ and $G$, and set $H := [H_F \mid H_G] \in \C^{6 \times |T|}$. The matrix $R_T \in \C^{6 \times |T|}$ with columns $\{r_i : i \in T\}$ factors as $R_T = H M_T$ with $|\det M_T|^2 = \|\bigwedge_{i \in T} r_i\|^2 = d \lambda_J$. For any $z \in \C$, the true no-$c$ count generating polynomial on $T$ is
\[
  \Phi_T(z) := \det\!\bigl((z P_a + P_b)_{T,T}\bigr)
             = \det\!\bigl(R_T^* (I_W + (z-1) P_a) R_T\bigr)
             = d \lambda_J \det\!\bigl(I_{|T|} + (z-1) H^* P_a H\bigr).
\]
Writing $P_a = B_A B_A^*$ for the orthonormal frame $B_A := [a_0 \mid a_1] \in \C^{6 \times 2}$ of $A$ (so $\alpha_A = (B_A)_{:,0} \wedge (B_A)_{:,1}$), the determinant identity $\det(I + XY) = \det(I + YX)$ gives
\[
  \det\!\bigl(I_{|T|} + (z-1) H^* B_A B_A^* H\bigr)
  = \det\!\bigl(I_2 + (z-1) B_A^* H H^* B_A\bigr)
  = \det\!\bigl(B_A^* D(z) B_A\bigr),
\]
where $D(z) := z P_{F \oplus G} + P_{K \ominus G}$ acts on $W = F \oplus G \oplus (K \ominus G)$. By the exterior inner product identity $\det(\langle a_p, D(z) a_q \rangle) = \langle \alpha_A, (\bigwedge^2 D(z)) \alpha_A \rangle$, and orthogonality of the summands $f_I \wedge \eta_I$ in~\eqref{eq:alphaA-decomp} (each $f_I$ lies in $\bigwedge^{|I|} F$, where $D(z)$ acts as multiplication by $z$), we obtain
\[
  \det\!\bigl(B_A^* D(z) B_A\bigr)
  = \sum_{I \in \mathcal{I}} z^{|I|} \Bigl\langle \eta_I, \Bigl(\bigwedge\nolimits^{2-|I|} D_K(z)\Bigr) \eta_I \Bigr\rangle,
\]
where $D_K(z) := z P_G + P_{K \ominus G}$ on $K$. For each $I \in \mathcal{I}$, let $B_{D_I} \in \C^{6 \times (2-|I|)}$ be an orthonormal frame of $D_I$ (the empty frame when $|I| = 2$, where $D_I = \{0\}$ and $P_{D_I} = 0$). Then $\eta_I / \|\eta_I\|$ equals a complex phase $\theta_I$ ($|\theta_I| = 1$) times the exterior product of the columns of $B_{D_I}$ (in degree~$0$, the empty wedge is $1 \in \bigwedge^0 K = \C$, while the normalized scalar $\eta_I / \|\eta_I\| = \theta_I$ has $|\theta_I| = 1$). Since $|\theta_I|^2 = 1$ cancels in the Hermitian pairing (and the empty determinant equals~$1$), reversing the same two identities gives
\begin{align*}
  \Bigl\langle \eta_I, \Bigl(\bigwedge\nolimits^{2-|I|} D_K(z)\Bigr) \eta_I \Bigr\rangle
  &= \|\eta_I\|^2 \det\!\bigl(B_{D_I}^* (I_K + (z-1) H_G H_G^*) B_{D_I}\bigr) \\
  &= \|\eta_I\|^2 \det\!\bigl(I_{|J|} + (z-1) H_G^* P_{D_I} H_G\bigr).
\end{align*}
Since the columns $\{P_K e_j : j \in J\}$ factor as $H_G M_J$ with $|\det M_J|^2 = \lambda_J$, multiplying by $d \lambda_J$ yields
\[
  \Phi_T(z)
  = d \sum_{I \in \mathcal{I}} \|\eta_I\|^2 z^{|I|} \det\!\bigl((z P_{D_I} + P_{K \ominus D_I})_{J,J}\bigr).
\]
By Lemma~\ref{lem:small-rank}, $\det((z P_{D_I} + P_{K \ominus D_I})_{J,J})$ is the exact no-$c$ count generating polynomial of $\mathbb{P}_I$ on $J$. Multiplying by $z^{|I|}$ adds the $|I|$ copies of color $a$ placed on $S$, and Branch~2 always places at least one $c$ inside $S \subseteq T$ (contributing $0$ to no-$c$ counts on $T$). Comparing coefficients of $z^k$ proves~(2).

\emph{Proof of~(1) (conditional $c$-pair law).} Let $Q \in \binom{[6]}{2}$. If $Q \cap S \ne \varnothing$, Branch~1 places no $c$ in $S$, so $\mathbb{P}_{S,c}[S_c(w) = Q] = (1 - d) \mu_C(Q \mid Q \cap S \ne \varnothing) = \mu_C(Q)$ (and $0 = \mu_C(Q)$ when $d = 1$). Now suppose $Q \subseteq S^c$; only Branch~1 can produce $Q$. Under $\mathbb{P}_I$ ($I \in \mathcal{I}$), merging colors $a$ and $b$ in the polynomial identity of Lemma~\ref{lem:small-rank} (setting $x_a = x_b = 1$, $x_c = 0$, and extracting the coefficient of $\prod_{j \in S^c \setminus J} \beta_j$) shows that the non-$c$ subset $R' := (S_a(w) \cup S_b(w)) \setminus S \subseteq S^c$ has inclusion probabilities
\[
  \Pr_{\mathbb{P}_I}[J \subseteq R'] = \det\!\bigl((P_{D_I} + P_{K \ominus D_I})_{J,J}\bigr) = \det((P_K)_{J,J}) = \lambda_J \qquad (\forall\, J \subseteq S^c),
\]
independent of $I$. Meanwhile, under the true projection-DPP law $\mu_W$ conditioned on $S \subseteq R$, the wedge factorization~\eqref{eq:wedge-factor} gives
\[
  \Pr_{R \sim \mu_W}[J \subseteq R \setminus S \mid S \subseteq R]
  = \frac{\|\bigwedge_{i \in S \cup J} r_i\|^2}{d} = \frac{d \lambda_J}{d} = \lambda_J \qquad (\forall\, J \subseteq S^c).
\]
By inclusion-exclusion (M\"obius inversion on the subset lattice of $S^c$), identical inclusion probabilities for all $J \subseteq S^c$ force identical probability laws on subsets of $S^c$. Taking complements inside $S^c$ shows $\Pr_{\text{Branch 1}}[S_c(w) = Q] = \mu_C(Q \mid Q \cap S = \varnothing) = \mu_C(Q)/d$. Multiplying by the Branch~1 weight $d$ gives $\mathbb{P}_{S,c}[S_c(w) = Q] = \mu_C(Q)$, completing the proof.
\end{proof}

\begin{corollary}[Single-Anchor and Conic Multi-Anchor Certificates]
\label{cor:anchors}
Suppose a $90$-word function $g : \mathcal{W}_6 \to \R_{\ge 0}$ lies in the linear span of the $15$ color-$c$ pair indicators and all no-$c$ multiset count indicators on supersets $T \supseteq S$ ($1 \le |S| \le 3$). Then $\sum_{w \in \mathcal{W}_6} g(w) \RePart z_w(U) \ge 0$ for every $U \in U(6)$. More generally, if $d f(w|_{[4]}) = \sum_{r=1}^m g^{(r)}(w)$ on $\mathcal{W}_6$ for a positive integer $d$ where each $g^{(r)} \ge 0$ pointwise on $\mathcal{W}_6$ lies in its own anchor span $(S_r, c_r)$, then $L_f(U) \ge 0$ for every $U \in U(6)$.
\end{corollary}

\begin{proof}
Expanding $g$ in the $(S, c)$-anchor indicator basis and applying Proposition~\ref{prop:signed-laplace} expresses the signed expectation $\sum_{w \in \mathcal{W}_6} g(w) \RePart z_w(U)$ as the same linear combination of true $c$-pair probabilities and no-$c$ count determinants. By Lemma~\ref{lem:cond-coupling}, this equals $\mathbb{E}_{w \sim \mathbb{P}_{S,c}}[g(w)] \ge 0$. For a conic sum, summing over $r = 1, \dots, m$ yields $d L_f(U) = \sum_{r=1}^m \mathbb{E}_{\mathbb{P}_{S_r, c_r}}[g^{(r)}] \ge 0$ (even though different summands use different laws $\mathbb{P}_{S_r, c_r}$).
\end{proof}

Exact integer verification checks $36$ single-anchor identities, of which $17$ orbits ($1{,}512$ facets: Orbits $4, 9, 15, 16, 35, 46, 48, 50, 67, 77, 78, 85, 109, 116, 137, 138, 151$, all with singleton anchor $|S| = 1$ and denominators $d \in \{1, 2\}$) are disjoint from the two-factor family of Section~\ref{sec:twofactor}. Five additional orbits ($576$ facets: Orbits $57, 61, 62, 182, 247$) admit exact denominator-$2$ conic decompositions pairing the two hidden-row singleton anchors $(S = \{4\}, c = 0)$ and $(S = \{5\}, c = 0)$.

\subsection{Three-Row Local Inequality for Orbit 152}

\begin{proposition}[Orbit 152: Three-Row Local Reduction]
\label{prop:orbit152}
For Orbit~152 ($48$ facets, maximum primitive slack $2$), $L_{152}(U) \ge 0$ for every $U \in U(6)$.
\end{proposition}

\begin{proof}
Direct inspection of the $30$-coordinate integer vector $\ell^{(152)}$ confirms zero coefficient on every coordinate involving row~$2$; equivalently, as verified on all $54$ words in $\mathcal{W}_4$, $f_{152}(w_0, w_1, w_2, w_3)$ depends solely on the three-row restriction $u = (w_0, w_1, w_3) \in \{0,1,2\}^3$ and satisfies $f_{152} \ge 0$. Every non-monochromatic three-letter word $u \in \mathcal{W}_3 := \{u \in \{0,1,2\}^3 : \max_a n_a(u) \le 2\}$ ($|\mathcal{W}_3| = 24$) extends to at least one word in $\mathcal{W}_4$ by setting $w_2$ to a color occurring fewer than twice in $u$; thus $\tilde{f}_{152}(u) := f_{152}(w) \ge 0$ is well defined on all $24$ words of $\mathcal{W}_3$.

For any $U \in U(6)$, the $3 \times 3$ compression $A'_a := (P_a)_{\{0,1,3\},\{0,1,3\}}$ ($a = 0,1,2$) is a three-outcome POVM on $\C^3$ with $\rank(A'_a) \le 2$. By Corollary~\ref{cor:reduction}(1) ($\POVM(3,3)$) and Lemma~\ref{lem:support}, there exists a probability law $W_3$ supported on $\mathcal{W}_3$ reproducing every polynomial coefficient of $(A'_0, A'_1, A'_2)$, and hence every moment coordinate with nonzero weight in $\ell^{(152)}$. Therefore $L_{152}(U) = \sum_{u \in \mathcal{W}_3} W_3(u) \tilde{f}_{152}(u) \ge 0$.
\end{proof}

\subsection{Exterior-Volume Inequality for Orbit 97}

\begin{proposition}[Orbit 97: Exterior-Volume Singular-Value Bound]
\label{prop:orbit97}
For Orbit~97 ($72$ facets, maximum primitive slack $1$), $L_{97}(U) \ge 0$ for every $U \in U(6)$.
\end{proposition}

\begin{proof}
Set $S := \{0, 1\}$, $O := \{2, 3, 4, 5\}$ (identifying subsets with the coordinate subspaces $\C^S, \C^O \subset \C^6$), $r := e_2$, and $s := e_3$. Partition $U = [X \mid Y \mid Z] \in U(6)$ into its three $6 \times 2$ orthonormal color blocks for colors $0, 1, 2$. For $v \in \{r, s\}$, let $m(v) := [x_0 x_1^2] \det((x_0 P_0 + x_1 P_1)_{S \cup \{v\}, S \cup \{v\}})$ be the $011$ count probability on $S \cup \{v\}$, and define
\[
  G := |p_0(0,2)|^2 + |p_0(1,2)|^2, \qquad z := |p_2(2,4)|^2 + |p_2(2,5)|^2.
\]
Exact evaluation on all $90$ balanced words in $\mathcal{W}_6$ (checked verbatim by both verifiers) together with Proposition~\ref{prop:signed-laplace} yields the identity
\begin{equation}
\label{eq:L97}
  L_{97}(U) = G + z + m(r) - m(s).
\end{equation}

\emph{Step 1: Regular case $d > 0$ and singular-value basis.} Let $Z_S \in \C^{2 \times 2}$ and $Z_O \in \C^{4 \times 2}$ be the restrictions of $Z$ to rows $S$ and $O$, and set $d := \det(Z_O^* Z_O) \ge 0$. Assume first that $d > 0$, so $\rank(Z_O) = 2$. Put $W := (\ran Z)^\perp = \ran X \oplus \ran Y$ ($\dim W = 4$), $E := W \cap \C^O$, $D := \C^O \ominus E$, and $F := W \ominus E$. A vector $v \in \C^O$ lies in $W$ if and only if $Z_O^* v = 0$, so $E = \ker(Z_O^*)$ and $D = \ran(Z_O)$. Thus $\dim D = 2$, $\dim E = 4 - 2 = 2$, and $\dim F = 4 - 2 = 2$.

Since $E \perp \C^S$, the restriction $P_W|_{\C^S}$ maps $\C^S$ into $W \ominus E = F$. Take its singular-value decomposition: there exist orthonormal bases $\{s_1, s_2\}$ of $\C^S$ and $\{f_1, f_2\}$ of $F$ and singular values $\sqrt{t_1}, \sqrt{t_2} \in [0, 1]$ such that $P_W s_j = \sqrt{t_j} f_j$ ($j = 1, 2$). Decompose $f_j = P_S f_j + P_O f_j$. Because $f_j \in F = W \ominus E$ (hence $f_j \perp E$) and $P_S f_j \in \C^S \perp E$, we have $P_O f_j \in \C^O \ominus E = D$. Moreover $\langle s_k, P_S f_j \rangle = \langle P_W s_k, f_j \rangle = \sqrt{t_k} \delta_{jk}$, so $P_S f_j = \sqrt{t_j} s_j$, and hence $\langle P_O f_j, P_O f_k \rangle = \langle f_j, f_k \rangle - \langle P_S f_j, P_S f_k \rangle = (1 - t_j) \delta_{jk}$. Completing any zero vector arbitrarily to an orthonormal basis $\{d_1, d_2\}$ of $D$, we obtain
\begin{equation}
\label{eq:f-basis}
  f_j = \sqrt{t_j}\, s_j + \sqrt{1 - t_j}\, d_j \qquad (j = 1, 2).
\end{equation}
Since $P_S P_W P_S = I_S - Z_S Z_S^*$ has eigenvalues $t_1, t_2$ and $Z_S^* Z_S + Z_O^* Z_O = Z^* Z = I_2$, Sylvester's determinant identity gives
\[
  t_1 t_2 = \det(I_S - Z_S Z_S^*) = \det(I_2 - Z_S^* Z_S) = \det(Z_O^* Z_O) = d > 0.
\]
In particular, $0 < t_1, t_2 \le 1$.

\emph{Step 2: Exact formula for $m(v)/d$.} Let $\xi_E \in \bigwedge^2 E$ be a unit $2$-volume of $E$. Expand the unit $2$-volume $\alpha = x_1 \wedge x_2 \in \bigwedge^2 W$ of $\ran X$ in $W = F \oplus E$:
\[
  \alpha = a\, f_1 \wedge f_2 + f_1 \wedge u_1 + f_2 \wedge u_2 + b\, \xi_E,
  \qquad a, b \in \C,\quad u_1, u_2 \in E,
\]
with normalization $|a|^2 + \|u_1\|^2 + \|u_2\|^2 + |b|^2 = 1$. Set $R := u_1 u_1^* + u_2 u_2^* \succeq 0$ on $E$, so $\tr R + |b|^2 = 1 - |a|^2$. For any $w \in E$, interior contraction gives $\iota_w(x_1 \wedge x_2) = \langle w, x_1 \rangle x_2 - \langle w, x_2 \rangle x_1$, whose squared norm is $w^*(X X^*)w$. On the other hand, since $w \perp F$, $\iota_w \alpha = -\langle w, u_1 \rangle f_1 - \langle w, u_2 \rangle f_2 + b\, \iota_w \xi_E$ with $\|\iota_w \xi_E\|^2 = \|w\|^2$ (as $\dim E = 2$); taking squared norms and polarizing gives the compression $P_E (X X^*) P_E = R + |b|^2 I_E$ on $E$.

Now fix a coordinate basis vector $v \in \{r, s\} \subset \C^O$, write $v = v_E + v_D$ ($v_E \in E$, $v_D \in D$), and set $T := S \cup \{v\}$ so $T^c = O \setminus \{v\}$. Taking complementary $3 \times 3$ minors in $U = [X \mid Y \mid Z] \in U(6)$ exchanges rows $T \leftrightarrow T^c$ and columns $\{x_p, y_1, y_2\} \leftrightarrow \{x_{3-p}, z_1, z_2\}$, so
\[
  m(v) = \sum_{p=1}^2 |\det U_{T, \{x_p, y_1, y_2\}}|^2
       = \sum_{q=1}^2 |\det U_{T^c, \{x_q, z_1, z_2\}}|^2
       = \sum_{q=1}^2 \bigl\|(P_{T^c} x_q) \wedge (P_{T^c} z_1) \wedge (P_{T^c} z_2)\bigr\|^2.
\]
Because $T^c = \C^O \ominus \C v$ and $\|v\| = 1$, for any vectors $a_1, a_2, a_3 \in \C^O$ we have $\|(P_{T^c} a_1) \wedge (P_{T^c} a_2) \wedge (P_{T^c} a_3)\|^2 = \|v \wedge a_1 \wedge a_2 \wedge a_3\|^2$. Since $(P_O z_1) \wedge (P_O z_2) = \sqrt{d}\, \xi_D$ for a unit $2$-volume $\xi_D \in \bigwedge^2 D$ (saturating the $2$-plane $D$), writing $P_O x_q = y_q + w_q$ ($y_q \in E$, $w_q \in D$) eliminates the $D$-components of $v$ and $P_O x_q$:
\[
  v \wedge (P_O x_q) \wedge (P_O z_1) \wedge (P_O z_2) = \sqrt{d}\, (v_E \wedge y_q) \wedge \xi_D.
\]
Because $E \perp D$, taking squared norms gives $d \|v_E \wedge y_q\|^2 = d(\|v_E\|^2 \|y_q\|^2 - |\langle v_E, y_q \rangle|^2)$. Summing over $q = 1, 2$ and using $\sum_{q=1}^2 y_q y_q^* = P_E (X X^*) P_E = R + |b|^2 I_E$ (with $\tr(R + |b|^2 I_E) = \tr R + 2|b|^2$ since $\dim E = 2$) yields
\begin{equation}
\label{eq:mv-formula}
  \frac{m(v)}{d}
  = \|v_E\|^2 (\tr R + 2|b|^2) - v_E^* (R + |b|^2 I_E) v_E
  = (1 - |a|^2)\|v_E\|^2 - v_E^* R v_E.
\end{equation}

\emph{Step 3: Completed-square lower bound on $G/d$ and assembly.} Because $\{e_0, e_1\}$ and $\{s_1, s_2\}$ are orthonormal bases of $\C^S$, $G = |\langle s_1 \wedge r, \alpha \rangle|^2 + |\langle s_2 \wedge r, \alpha \rangle|^2$. Using~\eqref{eq:f-basis}, $r = r_E + r_D \in E \oplus D$, and orthogonality of $\C^S, E, D$, we compute directly for $j \in \{1, 2\}$ and $k := 3 - j$:
\[
  \langle s_j \wedge r, \alpha \rangle
  = \sqrt{t_j}\,\langle r_E, u_j \rangle + (-1)^{j-1} a \sqrt{t_j (1 - t_k)}\,\langle r_D, d_k \rangle.
\]
Dividing $|\langle s_j \wedge r, \alpha \rangle|^2$ by $d = t_j t_k$ gives
\[
  \frac{G}{d} = \sum_{j=1}^2 \frac{\bigl|\langle r_E, u_j \rangle + (-1)^{j-1} a \sqrt{1 - t_k}\,\langle r_D, d_k \rangle\bigr|^2}{t_k}.
\]
For every $x, y \in \C$ and $t \in (0, 1]$, completing the square gives the exact identity
\[
  \frac{|x + \sqrt{1 - t}\, y|^2}{t} - \bigl(|x|^2 - |y|^2\bigr)
  = \frac{|\sqrt{1 - t}\, x + y|^2}{t} \ge 0.
\]
Applying this to each summand with $t = t_k$, $x = \langle r_E, u_j \rangle$, $y = (-1)^{j-1} a \langle r_D, d_k \rangle$ and summing over $j = 1, 2$ gives
\[
  \frac{G}{d} \ge \sum_{j=1}^2 |\langle r_E, u_j \rangle|^2 - |a|^2 \sum_{k=1}^2 |\langle r_D, d_k \rangle|^2
  = r_E^* R r_E - |a|^2 \|r_D\|^2.
\]
Set $q := \|r_D\|^2 = 1 - \|r_E\|^2 \in [0, 1]$. Adding $m(r)/d + q$ using~\eqref{eq:mv-formula} yields
\[
  \frac{G + m(r)}{d} + q \ge (1 - |a|^2)\|r_E\|^2 - |a|^2 q + q = 1 - |a|^2.
\]
Since $G \ge 0$ and $m(r) \ge 0$, we also have $(G + m(r))/d + q \ge q$, hence
\begin{equation}
\label{eq:o97-lower}
  \frac{G + m(r)}{d} + q \ge \max(1 - |a|^2, q).
\end{equation}
Next, for any pair $\{i, j\} \subset O$, $(P_O z_1) \wedge (P_O z_2) = \sqrt{d}\,\xi_D$ gives $|p_2(i, j)|^2 = d \|(e_i)_D \wedge (e_j)_D\|^2$. Summing over $j \in O$ using $\sum_{j \in O} (e_j)_D (e_j)_D^* = P_D$ ($\tr P_D = 2$) gives $\sum_{j \in O} \|r_D \wedge (e_j)_D\|^2 = 2\|r_D\|^2 - \|r_D\|^2 = q$. Since the $j = 2$ term vanishes and the $j = 3$ term is $\|r_D \wedge s_D\|^2$, we obtain
\[
  \frac{z}{d} = \|r_D \wedge (e_4)_D\|^2 + \|r_D \wedge (e_5)_D\|^2 = q - \|r_D \wedge s_D\|^2.
\]
Finally, since $R \succeq 0$, $\|r_D \wedge s_D\|^2 \le \|r_D\|^2 \|s_D\|^2 = q \|s_D\|^2$, and $\|s_E\|^2 + \|s_D\|^2 = 1$,
\[
  \frac{m(s)}{d} + \|r_D \wedge s_D\|^2
  \le (1 - |a|^2)\|s_E\|^2 + q \|s_D\|^2
  \le \max(1 - |a|^2, q)
  \le \frac{G + m(r)}{d} + q.
\]
Rearranging and multiplying by $d > 0$ gives $L_{97}(U) = G + m(r) - m(s) + d(q - \|r_D \wedge s_D\|^2) \ge 0$.

\emph{Step 4: Density argument for $d = 0$.} Let $U \in U(6)$ be arbitrary with $\det(Z_O^* Z_O) = 0$. Pick any unitary $U_0 \in U(6)$ with $\det((Z_0)_O^* (Z_0)_O) > 0$ (for example, a permutation matrix placing color-$2$ columns on rows $\{4, 5\}$). Since $U^* U_0 \in U(6)$ is unitary, spectral diagonalization gives $U^* U_0 = V \diag(e^{i\theta_1}, \dots, e^{i\theta_6}) V^*$ for some $V \in U(6)$ and $\theta_1, \dots, \theta_6 \in \R$. Setting the skew-Hermitian matrix $H := V \diag(i\theta_1, \dots, i\theta_6) V^*$ yields $\exp(H) = U^* U_0$, hence $U \exp(H) = U_0$. The function $\phi(t) := \det(Z(t)_O^* Z(t)_O)$ along the smooth curve $U(t) := U \exp(t H)$ is real-analytic on $\R$ with $\phi(1) > 0$; hence $\phi$ is not identically zero, its zeros are isolated, and $\phi(t) > 0$ for all sufficiently small $t > 0$. By Step~3, $L_{97}(U(t)) \ge 0$ for all such $t > 0$. Letting $t \to 0^+$ by continuity of $L_{97}$ on $U(6)$ proves $L_{97}(U) \ge 0$.
\end{proof}

\section{Two-Factor Partial-Transpose and Projector Certificates}
\label{sec:twofactor}

We now turn to the algebraic sum-of-squares certificates covering the remaining $329$ orbits, starting with the $141$ two-factor orbits ($13{,}822$ facets).

\subsection{Complementary-Minor Factorization and Partial Transposition}

Fix a cyclic permutation $(a, b, c) \in \{(0,1,2), (1,2,0), (2,0,1)\}$ indexed by $h \in \{0,1,2\}$ ($a = h$, $b = h + 1 \bmod 3$, $c = h + 2 \bmod 3$), and set $u := p_a \in \C^{15}$ and $v := p_b \in \C^{15}$ indexed by sorted pairs $P := \binom{[6]}{2}$. For disjoint pairs $p, q \in P$, let $R := p \cup q$ ($|R| = 4$), $r := [6] \setminus R$, let $w(p, q) \in \mathcal{W}_6$ be the balanced word assigning $a$ to $p$, $b$ to $q$, and $c$ to $r$, and let
\[
  s_{pq} := (-1)^{|\{(i,j) \in p \times q : i > j\}|}
\]
be the sign of sorting $p$ followed by $q$ into ascending order in $R$.

\begin{lemma}[Two-Factor Complementary-Minor Identity]
\label{lem:twofactor-id}
For every $U \in U(6)$ and disjoint pairs $p, q \in P$ with $R = p \cup q$,
\[
  z_{w(p,q)}(U) = s_{pq}\, u_p v_q \, \overline{(u \wedge v)_R},
  \qquad\text{where}\qquad
  (u \wedge v)_R := \sum_{p' \sqcup q' = R} s_{p' q'}\, u_{p'} v_{q'}.
\]
\end{lemma}

\begin{proof}
Cyclically permuting the three two-column blocks of $U$ is an even permutation of the six columns, preserving $\det U$ and yielding $\sigma_{w(p,q)} = s_{pq}\, \sigma(R, r)$, where $\sigma(R, r)$ is the sign of sorting $R$ followed by $r$ into $(0,1,2,3,4,5)$. By Jacobi's complementary minor theorem for unitary matrices $U \in U(6)$,
\[
  p_c(r) \overline{\det U} = \sigma(R, r)\, \overline{\det U_{R, \{2a, 2a+1, 2b, 2b+1\}}}.
\]
Expanding $\det U_{R, \{2a, 2a+1, 2b, 2b+1\}}$ by two-block Laplace expansion along the two column pairs gives $(u \wedge v)_R$. Multiplying by $\sigma_{w(p,q)} u_p v_q$ and noting $\sigma(R, r)^2 = 1$ proves the identity.
\end{proof}

\begin{lemma}[Row-Orthogonality Contraction Identity]
\label{lem:contraction}
For every $U \in U(6)$, every pair of distinct colors $a \ne b$ in $\{0,1,2\}$, and all $i, j \in [6]$,
\begin{equation}
\label{eq:contraction}
  \sum_{k=0}^5 \overline{p_a(i, k)} \, p_b(j, k) = 0.
\end{equation}
\end{lemma}

\begin{proof}
Write $U_{:,\{2a,2a+1\}} = [a_1, a_2]$ and $U_{:,\{2b,2b+1\}} = [b_1, b_2]$. Expanding the $2 \times 2$ determinants directly yields
\begin{align*}
  \sum_{k=0}^5 \overline{p_a(i, k)} \, p_b(j, k)
  &= \sum_{k=0}^5 \bigl(\overline{a_{1,i} a_{2,k} - a_{2,i} a_{1,k}}\bigr)\bigl(b_{1,j} b_{2,k} - b_{2,j} b_{1,k}\bigr) \\
  &= \overline{a_{1,i}} b_{1,j} \langle a_2, b_2 \rangle
   - \overline{a_{1,i}} b_{2,j} \langle a_2, b_1 \rangle
   - \overline{a_{2,i}} b_{1,j} \langle a_1, b_2 \rangle
   + \overline{a_{2,i}} b_{2,j} \langle a_1, b_1 \rangle = 0,
\end{align*}
because the column blocks of distinct colors in $U \in U(6)$ are mutually orthogonal ($\langle a_\alpha, b_\beta \rangle = 0$ for all $\alpha, \beta \in \{1, 2\}$).
\end{proof}

\subsection{Two-Factor Certificate Soundness}

Let $f$ be a facet slack vector. A two-factor certificate consists of a positive integer $d \ge 1$ and, for each cyclic order $h \in \{0,1,2\}$, a collection of real symmetric integer positive semidefinite matrices $X^{(h)} \succeq 0$ indexed by $P \times P$ and block-diagonal by the sorted four-element row multiset of $p \cup q$ (omitted blocks are zero). Denote by $g^{(h)}_{w(p,q)} := X^{(h)}_{(p,q),(p,q)}$ the diagonal entries on the disjoint blocks ($p \cap q = \varnothing$), and suppose they allocate $d f$ across all $90$ balanced words:
\begin{equation}
\label{eq:2f-alloc}
  \sum_{h=0}^2 g^{(h)}_w = d\, f(w|_{[4]}) \qquad (\forall\, w \in \mathcal{W}_6).
\end{equation}
For each $h$, form the real symmetric matrix $T^{(h)}$ supported on disjoint blocks ($p \cap q = \varnothing$, $p' \cap q' = \varnothing$, $p \cup q = p' \cup q' = R$) by
\[
  T^{(h)}_{(p,q),(p',q')} := s_{pq} s_{p'q'} \bigl(g^{(h)}_{w(p,q)} + g^{(h)}_{w(p',q')}\bigr),
\]
and zero on all overlapping blocks. By Lemma~\ref{lem:twofactor-id}, for $u = p_h$ and $v = p_{h+1 \bmod 3}$,
\[
  (u \otimes v)^* T^{(h)} (u \otimes v)
  = \sum_{|R|=4} \sum_{\substack{p \sqcup q = R \\ p' \sqcup q' = R}}
    \overline{u_p v_q}\, s_{pq} s_{p'q'} (g^{(h)}_{w(p,q)} + g^{(h)}_{w(p',q')}) u_{p'} v_{q'}
  = 2 \sum_{w \in \mathcal{W}_6} g^{(h)}_w \RePart z_w(U).
\]

Now apply partial transposition $\Gamma_1$ on the first tensor factor to $M^{(h)} := T^{(h)} - 2 X^{(h)}$, defined by $(\Gamma_1 M)_{(r,q),(p,t)} := M_{(p,q),(r,t)}$. Direct index exchange gives, for all complex $u, v \in \C^{15}$,
\[
  (u \otimes v)^* M^{(h)} (u \otimes v) = (\bar{u} \otimes v)^* (\Gamma_1 M^{(h)}) (\bar{u} \otimes v).
\]
Because $M^{(h)}$ preserves the multiset sum $e_p + e_q = e_r + e_t$ in $\Z^6$ (where $e_p \in \{0,1\}^6$ is the indicator vector of pair $p$), $\Gamma_1 M^{(h)}$ is block-diagonal with respect to the signed difference $\delta := e_q - e_r = e_t - e_p \in \{-1, 0, +1\}^6$. Three block types arise:
\begin{enumerate}
  \item \emph{Disjoint transposed pairs ($r \cap q = \varnothing$).} If $e_p + e_q = e_r + e_t$ with $p \cap q = \varnothing$ and $r \cap q = \varnothing$, then $r = p$ and $t = q$, so the only contributing entry is the diagonal $M^{(h)}_{(p,q),(p,q)} = 2 g^{(h)}_{w(p,q)} - 2 X^{(h)}_{(p,q),(p,q)} = 0$. Every disjoint transposed block vanishes identically.
  \item \emph{Nonzero difference ($\delta = e_j - e_i$, $i \ne j$, $4$ coordinates).} Here $r = \{i, k\}$ and $q = \{j, k\}$ for $k \in [6] \setminus \{i, j\}$. After absorbing the antisymmetric orientation signs $\varepsilon(i, j; k) := (-1)^{\onevec_{k < i} + \onevec_{k < j}}$ into the block matrix $B^{(h)}_{i,j} \in \Z^{4 \times 4}$, the evaluation vector has coordinates $\overline{p_h(i, k)} p_{h+1}(j, k)$, which sum to zero by Lemma~\ref{lem:contraction} (the terms $k = i, j$ vanish). Thus this vector lies in $\ker(\onevec_4^\top) \subset \C^4$. The integer matrix $J_{\mathrm{off}} := 4 I_4 - \onevec_4 \onevec_4^\top$ satisfies $\onevec_4^\top J_{\mathrm{off}} = 0$, $J_{\mathrm{off}}^2 = 4 J_{\mathrm{off}}$, and acts as multiplication by $4$ on $\ker(\onevec_4^\top)$.
  \item \emph{Zero difference ($\delta = 0$, $15$ coordinates).} Here $r = q \in P$, and the evaluation vector $(\overline{u_p} v_p)_{p \in P}$ satisfies $\sum_{k \ne i} \overline{p_h(i, k)} p_{h+1}(i, k) = 0$ for every $i \in [6]$ by Lemma~\ref{lem:contraction} (with $\varepsilon(i, i; k) = +1$), so it lies in $\ker(D) \subset \C^{15}$, where $D \in \{0,1\}^{6 \times 15}$ is the vertex-edge incidence matrix of $K_6$. Since $D D^\top = 4 I_6 + \onevec_6 \onevec_6^\top$ has inverse $(D D^\top)^{-1} = \frac{1}{4} I_6 - \frac{1}{40} \onevec_6 \onevec_6^\top$ and $D^\top \onevec_6 = 2 \onevec_{15}$, the orthogonal projection onto $\ker(D)$ is $I_{15} - D^\top(D D^\top)^{-1} D = I_{15} - \frac{1}{4} D^\top D + \frac{1}{10} \onevec_{15} \onevec_{15}^\top$. Multiplying by $40$ gives the integer scaled projector
  \[
    J_{\mathrm{diag}} := 40 I_{15} - 10 D^\top D + 4 \onevec_{15} \onevec_{15}^\top,
    \qquad (J_{\mathrm{diag}})_{p,q} = 40 \delta_{pq} - 10 |p \cap q| + 4,
  \]
  which satisfies $D J_{\mathrm{diag}} = 0$, $J_{\mathrm{diag}}^2 = 40 J_{\mathrm{diag}}$, and acts as multiplication by $40$ on $\ker(D)$.
\end{enumerate}

\begin{proposition}[Soundness of Two-Factor Certificates]
\label{prop:twofactor}
Suppose $d \ge 1$ and integer symmetric matrices $X^{(h)}$ satisfy~\eqref{eq:2f-alloc}, every block of $X^{(h)}$ is positive semidefinite over $\R$, and every transposed residual block $B^{(h)}_{i,j}$ (size~$4$) and $B^{(h)}_{\mathrm{diag}}$ (size~$15$) satisfies $J_{\mathrm{off}} B^{(h)}_{i,j} J_{\mathrm{off}} \succeq 0$ and $J_{\mathrm{diag}} B^{(h)}_{\mathrm{diag}} J_{\mathrm{diag}} \succeq 0$ over $\R$. Then $L_f(U) \ge 0$ for every complex unitary $U \in U(6)$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:real-to-complex} (proved in Section~\ref{sec:threefactor}), every real symmetric PSD matrix is Hermitian PSD over $\C$. Thus $(u \otimes v)^* X^{(h)} (u \otimes v) \ge 0$, and for every complex vector $w$ in the relevant kernel ($\ker(\onevec_4^\top)$ or $\ker(D)$), $J w = \lambda w$ ($\lambda \in \{4, 40\}$) implies $\lambda^2 w^* B w = w^* (J B J) w \ge 0$, so $w^* B w \ge 0$. Summing across blocks gives $(u \otimes v)^* (T^{(h)} - 2 X^{(h)}) (u \otimes v) \ge 0$, hence $(u \otimes v)^* T^{(h)} (u \otimes v) \ge 2 (u \otimes v)^* X^{(h)} (u \otimes v) \ge 0$. Summing over $h = 0,1,2$ and applying~\eqref{eq:2f-alloc} gives $2 d L_f(U) \ge 0$, so $L_f(U) \ge 0$.
\end{proof}

Exact Bareiss verification (Section~\ref{sec:threefactor}) confirms $141$ orbits ($13{,}822$ facets, $3{,}952$ stored integer PSD Gram blocks plus $3{,}406$ projected residual block checks, denominators $d \in [1, 351{,}288{,}000]$) in this family.

\section{Three-Factor Partial-Transpose Certificates and Exact Bareiss PSD Verification}
\label{sec:threefactor}

We certify the remaining $188$ representatives ($24{,}846$ facets, including Orbit~216) by exact zero-shift three-factor integer Gram certificates.

\subsection{Three-Factor Tensor Lift, Torus Blocks, and Contraction Kernels}

Form the $3{,}375$-dimensional unit tensor product
\[
  x := p_0 \otimes p_1 \otimes p_2 \in \C^{15^3} = \C^{3375},
\]
indexed by triples $t = (a, b, c) \in P^3$. For a primitive facet slack vector $f$, define the real symmetric $3375 \times 3375$ matrix $G$ supported on the $90$ disjoint triples ($a \sqcup b \sqcup c = [6]$, corresponding to $w \in \mathcal{W}_6$) by
\[
  G_{u, v} := \frac{1}{2}\, \sigma_u \sigma_v \bigl(f(u|_{[4]}) + f(v|_{[4]})\bigr) \qquad (u, v \in \mathcal{W}_6),
\]
and zero on all other entries. Since $\sum_{w \in \mathcal{W}_6} \sigma_w x_w = \det U$ (Proposition~\ref{prop:signed-laplace}), we have $\overline{x_u} \sigma_u \det U = \overline{z_u(U)}$ and $x_v \sigma_v \overline{\det U} = z_v(U)$, whence
\[
  x^* G x
  = \frac{1}{2} \sum_{u, v \in \mathcal{W}_6} \overline{x_u}\, \sigma_u \sigma_v (f_u + f_v) x_v
  = \frac{1}{2} \sum_{u \in \mathcal{W}_6} f_u \overline{z_u(U)} + \frac{1}{2} \sum_{v \in \mathcal{W}_6} f_v z_v(U)
  = L_f(U).
\]

For $h \in \{0, 1, 2\}$, let $x^{(h)} \in \C^{3375}$ be obtained from $x$ by complex-conjugating factor $h$ (so $x^{(0)} = \overline{p_0} \otimes p_1 \otimes p_2$, etc.), and let $\Gamma_h$ be the partial-transpose involution on $3375 \times 3375$ matrices exchanging the $h$-th pair index between row and column:
\[
  (\Gamma_0 R)_{(a,b,c),(a',b',c')} := R_{(a',b,c),(a,b',c')},
\]
and analogously for $\Gamma_1$ and $\Gamma_2$. Direct index exchange gives, for every matrix $R$ and every complex $U \in U(6)$,
\begin{equation}
\label{eq:pt-identity}
  x^* (\Gamma_h R) x = (x^{(h)})^* R x^{(h)} \qquad (h \in \{0, 1, 2\}).
\end{equation}

Under independent row phase scaling $U \mapsto \diag(e^{i\theta_0}, \dots, e^{i\theta_5}) U$, coordinate $(a, b, c)$ of $x$ acquires phase $\exp(i \sum_{r=0}^5 m_r \theta_r)$ with torus weight $m = e_a + e_b + e_c \in \Z_{\ge 0}^6$, while coordinate $(a, b, c)$ of $x^{(h)}$ acquires signed torus weight $m^{(h)} \in \Z^6$ having a minus sign on factor $h$ (e.g., $m^{(0)} = -e_a + e_b + e_c$). Torus invariance partitions the $3{,}375$ coordinates into block layouts:
\begin{itemize}
  \item For the unconjugated layout ($h = -1$): $336$ blocks partitioning all $3{,}375$ coordinates, with maximum block size $90$ (the disjoint-triple block $m = (1,1,1,1,1,1)$) and $\sum_B \binom{|B|+1}{2} = 37{,}290$ symmetric lower-triangle slots ($71{,}205$ ordered entries).
  \item For each conjugated layout ($h \in \{0, 1, 2\}$): $486$ blocks partitioning all $3{,}375$ coordinates, with maximum block size $53$ and the exact same $37{,}290$ symmetric slots: each partial transpose $\Gamma_h$ maps symmetric torus-invariant pairs bijectively onto the $37{,}290$ common slots (verified explicitly by both checkers).
\end{itemize}
Together, the four layouts contain $336 + 3 \times 486 = 1{,}794$ blocks per certificate.

For each $h \in \{0, 1, 2\}$ and each block $B$ of layout $h$, Lemma~\ref{lem:contraction} supplies the contraction equations $\sum_{k=0}^5 \overline{p_h(i, k)} p_b(j, k) = 0$ ($b \ne h$, all $i, j \in [6]$). Multiplying each equation by any fixed coordinate $p_c(q)$ of the third color ($c \notin \{h, b\}$) produces a linear equation with coefficients in $\{-1, 0, +1\}$ (the signs $(-1)^{\onevec_{k < i} + \onevec_{k < j}}$ of sorting oriented pairs) supported strictly within a single torus block $B$, because replacing $(k, k)$ in factors $(h, b)$ preserves $-e_{a_h} + e_{a_b} + e_{a_c}$. Denote the resulting integer constraint matrix on block $B$ by $A_B$. Exact rational reduced row echelon form computes a basis of $\ker_\Q(A_B)$; clearing denominators columnwise yields an integer matrix $K_B \in \Z^{|B| \times k_B}$ whose columns are directly re-checked to satisfy $A_B K_B = 0$. Because $A_B$ has real entries, complexification preserves the basis:
\[
  x^{(h)}_B \in \ker_\C(A_B) = K_B \C^{k_B} \qquad (\forall\, U \in U(6)).
\]
Across all $486$ blocks of a single conjugated layout $h \in \{0, 1, 2\}$, contraction reduces the ambient dimension from $3{,}375$ to $\sum_B k_B = 2{,}331$ (maximum $k_B = 27$). Including the $3{,}375$ unconjugated coordinates ($K_B = I_{|B|}$ for $h = -1$), each three-factor certificate has exactly $3{,}375 + 3 \times 2{,}331 = 10{,}368$ restricted rows and columns.

\subsection{Certificate Definition and Real-to-Complex PSD Soundness}

A three-factor certificate supplies a positive even integer scale $D$ and three real symmetric integer matrices $R_0, R_1, R_2$ stored on the $37{,}290$ common torus-invariant slots (packed after applying $\Gamma_h$). We \emph{define} the untransposed integer matrix $R_*$ by construction as the exact residual
\begin{equation}
\label{eq:Rstar}
  R_* := D G - \sum_{h=0}^2 \Gamma_h R_h.
\end{equation}
Notice that the matrix identity $R_* + \sum_{h=0}^2 \Gamma_h R_h = D G$ holds by definition of $R_*$ (and the verifiers additionally unpack all four physical block layouts, undo each $\Gamma_h$, and re-check exact slot-by-slot equality against $D G$); the \emph{substantive machine-checked theorem} for each orbit is that $R_*$ and the three contraction-kernel-restricted matrices $K_B^\top (R_h)_B K_B$ are positive semidefinite with zero shift on all $1{,}794$ blocks.

\begin{lemma}[Real Symmetric PSD Implies Complex Hermitian PSD]
\label{lem:real-to-complex}
Let $H \in \Z^{k \times k}$ be a real symmetric matrix satisfying $v^\top H v \ge 0$ for all $v \in \R^k$. Then $c^* H c \ge 0$ for all $c \in \C^k$.
\end{lemma}

\begin{proof}
Write $c = u + i w$ with $u, w \in \R^k$. Because $H^\top = H$ has real entries, $w^\top H u = (w^\top H u)^\top = u^\top H w$, so the imaginary cross terms cancel identically:
\[
  c^* H c = (u^\top - i w^\top) H (u + i w)
          = u^\top H u + w^\top H w + i(u^\top H w - w^\top H u)
          = u^\top H u + w^\top H w \ge 0. \qedhere
\]
\end{proof}

\begin{theorem}[Soundness of Three-Factor Certificates on $U(6)$]
\label{thm:threefactor}
Suppose $D > 0$ is an even integer and $R_0, R_1, R_2$ are torus-invariant real symmetric integer matrices such that every block of $R_* := D G - \sum_{h=0}^2 \Gamma_h R_h$ is positive semidefinite over $\R$, and for every $h \in \{0,1,2\}$ and every torus block $B$ of layout $h$, the integer symmetric matrix $H_{h,B} := K_B^\top (R_h)_B K_B$ is positive semidefinite over $\R$. Then $L_f(U) \ge 0$ for every complex unitary $U \in U(6)$.
\end{theorem}

\begin{proof}
Fix any $U \in U(6)$. For each $h \in \{0,1,2\}$ and each block $B$, $x^{(h)}_B \in \ker_\C(A_B) = K_B \C^{k_B}$, so there exists $c_{h,B} \in \C^{k_B}$ with $x^{(h)}_B = K_B c_{h,B}$. By Lemma~\ref{lem:real-to-complex},
\[
  (x^{(h)}_B)^* (R_h)_B x^{(h)}_B = c_{h,B}^* H_{h,B} c_{h,B} \ge 0,
\]
and likewise $x_B^* (R_*)_B x_B \ge 0$ on every block of $R_*$. Summing over all blocks and invoking~\eqref{eq:pt-identity} and~\eqref{eq:Rstar} gives
\[
  D \, L_f(U) = x^* (D G) x = x^* R_* x + \sum_{h=0}^2 x^* (\Gamma_h R_h) x
              = x^* R_* x + \sum_{h=0}^2 (x^{(h)})^* R_h x^{(h)} \ge 0.
\]
Since $D > 0$, we conclude $L_f(U) \ge 0$ for every $U \in U(6)$.
\end{proof}

\subsection{Exact Fraction-Free Bareiss Schur-Complement PSD Decision}

Every positive semidefiniteness assertion in both the two-factor certificates (Section~\ref{sec:twofactor}) and the three-factor certificates (Theorem~\ref{thm:threefactor}) is verified with zero floating-point proof arithmetic, zero diagonal shifts, and zero Gershgorin or numerical Cholesky bounds by fraction-free Bareiss Schur-complement elimination~\cite{Bareiss1968,Zhang2005} with explicit nullspace certification.

\begin{proposition}[Soundness of Fraction-Free Bareiss Elimination with Null Pivots]
\label{prop:bareiss}
Let $H \in \Z^{k \times k}$ be a symmetric integer matrix, and apply the following exact integer procedure:
\begin{enumerate}
  \item Let $\iota(0) < \iota(1) < \dots < \iota(m - 1)$ be the retained indices $i \in [k]$ with $H_{ii} \ne 0$. For every discarded index $i \in [k] \setminus \iota([m])$, verify that the entire $i$-th row of $H$ vanishes (recording the coordinate unit vector $e_i \in \ker H$). If $m = 0$, accept with rank $0$. Otherwise, form the retained principal submatrix $A^{(0)} \in \Z^{m \times m}$ with entries $A^{(0)}_{ij} := H_{\iota(i),\iota(j)}$ ($0 \le i, j < m$), initialize the compacted pivot set $P_{\mathrm{loc}} := \varnothing$ (corresponding to original pivot indices $P := \iota(P_{\mathrm{loc}}) \subseteq [k]$), and set the previous positive pivot $q := 1$.
  \item For $s = 0, 1, \dots, m - 1$, let $d := A^{(s)}_{ss}$:
  \begin{itemize}
    \item If $d < 0$, reject.
    \item If $d = 0$, verify that $A^{(s)}_{s, j} = 0$ for all $j \in \{s, \dots, m - 1\}$ (otherwise reject), solve the upper-triangular system on $P_{\mathrm{loc}} \cup \{s\}$ backward for an integer vector $\tilde{z} \in \Z^m$ supported on $P_{\mathrm{loc}} \cup \{s\}$ with $\tilde{z}_s > 0$, embed it into $\Z^k$ by $z_{\iota(j)} := \tilde{z}_j$ for $j \in [m]$ and $z_i := 0$ for $i \notin \iota([m])$ (so $z$ is supported on $P \cup \{\iota(s)\}$ with $z_{\iota(s)} > 0$), and verify $H z = 0$ directly on the original matrix $H$. Leave $P_{\mathrm{loc}}$, $P$, and $q$ unchanged, carry the trailing submatrix forward unchanged ($A^{(s+1)}_{ij} := A^{(s)}_{ij}$ for $s < i \le j < m$), and proceed to $s + 1$.
    \item If $d > 0$, append $s$ to $P_{\mathrm{loc}}$ (equivalently append $\iota(s)$ to $P$), update the remaining upper triangle for $s < i \le j < m$ by
    \begin{equation}
    \label{eq:bareiss-update}
      A^{(s+1)}_{ij} := \frac{d \, A^{(s)}_{ij} - A^{(s)}_{si} A^{(s)}_{sj}}{q},
    \end{equation}
    verifying zero remainder at every division, and set $q \leftarrow d$.
  \end{itemize}
\end{enumerate}
If the procedure terminates without rejecting, then $H \succeq 0$ over $\R$ with exact rank $r = |P|$ and exact nullity $k - r$.
\end{proposition}

\begin{proof}
If $m = 0$, then every row of $H$ vanishes and $H = 0 \succeq 0$ with rank $0$. Assume $m \ge 1$, and set $\tilde{H} := A^{(0)} = H_{\iota([m]), \iota([m])} \in \Z^{m \times m}$. Let $R_s := \{s, \dots, m - 1\}$ for $0 \le s \le m$. We maintain by induction on $s$ the invariant that $q = \det(\tilde{H}_{P_{\mathrm{loc}}, P_{\mathrm{loc}}}) = \det(H_{P, P}) > 0$ (with $\det(\varnothing) = 1$) and that the upper triangle of $A^{(s)}_{R_s, R_s}$ (extended symmetrically) equals $q$ times the exact Schur complement $S^{(s)} := \tilde{H}_{R_s, R_s} - \tilde{H}_{R_s, P_{\mathrm{loc}}} \tilde{H}_{P_{\mathrm{loc}}, P_{\mathrm{loc}}}^{-1} \tilde{H}_{P_{\mathrm{loc}}, R_s}$. At $s = 0$, $P_{\mathrm{loc}} = \varnothing$, $q = 1$, $R_0 = [m]$, and $A^{(0)}_{R_0, R_0} = \tilde{H} = S^{(0)}$.

When $d = A^{(s)}_{ss} = q S^{(s)}_{ss} = 0$ and $A^{(s)}_{s, j} = 0$ for all $j \in R_s$, row $s$ (and by symmetry column $s$) of the Schur complement $S^{(s)}$ vanishes. Dropping index $s$ therefore leaves $P_{\mathrm{loc}}$, $q$, and the Schur complement on $R_{s+1} = R_s \setminus \{s\}$ identically unchanged, so carrying $A^{(s+1)}_{R_{s+1}, R_{s+1}} := A^{(s)}_{R_{s+1}, R_{s+1}}$ forward preserves the invariant. Meanwhile, the directly checked identity $H z = 0$ exhibits an exact integer kernel vector supported on $P \cup \{\iota(s)\}$ whose unique nonzero coordinate among non-pivot indices in $[k]$ is at $\iota(s)$ (with $z_{\iota(s)} > 0$).

When $d > 0$, since $q = \det(\tilde{H}_{P_{\mathrm{loc}}, P_{\mathrm{loc}}}) > 0$ and $S^{(s)}_{ss} = d/q > 0$, the Schur determinant formula gives $\det(\tilde{H}_{P_{\mathrm{loc}} \cup \{s\}, P_{\mathrm{loc}} \cup \{s\}}) = \det(\tilde{H}_{P_{\mathrm{loc}}, P_{\mathrm{loc}}}) S^{(s)}_{ss} = d > 0$. By Sylvester's determinant identity~\cite{Bareiss1968,Zhang2005}, for all $i, j \in R_{s+1}$ with $i \le j$,
\[
  q \cdot \det\!\bigl(\tilde{H}_{P_{\mathrm{loc}} \cup \{s, i\}, P_{\mathrm{loc}} \cup \{s, j\}}\bigr)
  = d \, A^{(s)}_{ij} - A^{(s)}_{si} A^{(s)}_{sj},
\]
so the quotient in~\eqref{eq:bareiss-update} is an exact integer equal to $\det(\tilde{H}_{P_{\mathrm{loc}} \cup \{s, i\}, P_{\mathrm{loc}} \cup \{s, j\}}) = d \cdot S^{(s+1)}_{ij}$, preserving the invariant with $P_{\mathrm{loc}} \leftarrow P_{\mathrm{loc}} \cup \{s\}$ and $q \leftarrow d$.

At termination, note that $r = |P| = |P_{\mathrm{loc}}| \ge 1$ (since $A^{(0)}_{00} = H_{\iota(0),\iota(0)} \ne 0$ and acceptance forces $A^{(0)}_{00} > 0$). Every leading principal minor of the $r \times r$ submatrix $H_{P, P} = \tilde{H}_{P_{\mathrm{loc}}, P_{\mathrm{loc}}}$ (in pivot order) equals one of the strictly positive pivots $d > 0$, so $H_{P, P} \succ 0$ by Sylvester's criterion~\cite{Zhang2011}. Set $P^c := [k] \setminus P$. The $k - m$ discarded zero-row coordinate vectors $\{e_i : i \in [k] \setminus \iota([m])\}$ together with the $m - r$ embedded null-pivot vectors $z$ form $k - r$ linearly independent vectors in $\ker H$, because each has a distinct unique nonzero coordinate in $P^c$ (index $i$ for $e_i$, and $\iota(s)$ for the null pivot at step $s$). Thus $\dim \ker H \ge k - r$, while $\rank H \ge \rank(H_{P, P}) = r$, forcing $\rank H = r$. Let $\Pi \in \{0,1\}^{k \times k}$ be the permutation matrix ordering $P$ before $P^c$, so that
\[
  \Pi^\top H \Pi = \begin{pmatrix} H_{P, P} & H_{P, P^c} \\ H_{P^c, P} & H_{P^c, P^c} \end{pmatrix}.
\]
Since $\rank(\Pi^\top H \Pi) = r = \rank(H_{P, P})$, the Schur complement $H_{P^c, P^c} - H_{P^c, P} H_{P,P}^{-1} H_{P, P^c}$ vanishes identically (with the $P^c$ block vacuous when $r = k$), and congruent block diagonalization yields
\[
  \begin{pmatrix} I_r & 0 \\ -H_{P^c, P} H_{P,P}^{-1} & I_{k-r} \end{pmatrix}
  (\Pi^\top H \Pi)
  \begin{pmatrix} I_r & -H_{P,P}^{-1} H_{P, P^c} \\ 0 & I_{k-r} \end{pmatrix}
  = \begin{pmatrix} H_{P, P} & 0 \\ 0 & 0 \end{pmatrix} \succeq 0,
\]
proving $\Pi^\top H \Pi \succeq 0$ and therefore $H \succeq 0$ over $\R$.
\end{proof}

\begin{remark}[Certificate Discovery Outside the Trust Base]
\label{rem:discovery}
The numerical search used to discover the $188$ zero-shift three-factor certificates does not enter the logical proof: every stored integer certificate is self-certifying via Theorem~\ref{thm:threefactor} and Proposition~\ref{prop:bareiss}. For reproducibility of methodology, we note briefly that candidates were discovered by Douglas-Rachford splitting between the affine sum constraint and the contraction-kernel PSD cones, followed by sparse Markowitz elimination modulo $2^{31} - 1$ and Dixon $p$-adic lifting~\cite{Dixon1982} (with variable-limb lifting schedules on the initial $121$ orbits). For the final $67$ orbits, this search was paired with iterative kernel enlargement (facial reduction) and eight-limb Dixon lifting: extracting positive eigenspaces of the dual update residual $X - S$ on active blocks, rounding basis vectors to small integers via pivoted QR, and imposing exact stabilizer-equivariant nullspace equations $Z^\top R_h K = 0$ and $Z^\top (D G - \sum_h \Gamma_h R_h) = 0$. Across those $67$ orbits, the number of successful kernel-enlargement stages ranged from $0$ to $7$ (Orbit~216 used $7$ stages; Orbit~227 accumulated $618$ added kernel dimensions). All $188$ resulting certificates fit in signed $64$-bit integer storage with positive even scales $D \in [2^{30}, 2^{43}]$ (specifically $1{,}073{,}741{,}824 \le D \le 8{,}796{,}093{,}022{,}208$) and zero PSD shift; all proof replay uses arbitrary-precision integer arithmetic.
\end{remark}

\section{Completion of the Proof, Dual Verification, and Trust Boundary}
\label{sec:verification}

\subsection{Assembly of Theorems~\ref{thm:povm43} and~\ref{thm:mdo}}

\begin{proof}[Proof of Theorems~\ref{thm:povm43} and~\ref{thm:mdo}]
By Lemma~\ref{lem:rank-transfer} and Corollary~\ref{cor:reduction}, proving $\POVM(4,3)$ reduces to the rank-$(2,2,2)$ compressions of $U \in U(6)$. By Proposition~\ref{prop:collapse} and Theorem~\ref{thm:census}, for a given $U \in U(6)$ the moment vector $v(U)$ lies in $P_{(2,2,2)}(4,3)$ if and only if it satisfies all $40{,}876$ facet inequalities across the $353$ disjoint $S_3 \times S_4$-orbits. Table~\ref{tab:families} partitions the $353$ orbit representatives into six disjoint proved families: $141$ orbits by Proposition~\ref{prop:twofactor}, $17$ single-anchor and $5$ conic multi-anchor orbits by Corollary~\ref{cor:anchors}, Orbit~152 by Proposition~\ref{prop:orbit152}, Orbit~97 by Proposition~\ref{prop:orbit97}, and $188$ orbits (including Orbit~216) by Theorem~\ref{thm:threefactor} and Proposition~\ref{prop:bareiss}. Thus, for every representative $f$ we have proved $L_f(V) \ge 0$ for every $V \in U(6)$. Given any facet $g \cdot f$ ($g \in S_3 \times S_4$) and any $U \in U(6)$, $G$-equivariance (Section~\ref{sec:census}) gives $L_{g \cdot f}(U) = L_f(g^{-1} \cdot U) \ge 0$, where the group action permutes the first four visible rows and the three two-column color blocks of $U$. Hence $v(U)$ satisfies all $40{,}876$ facet inequalities for every $U \in U(6)$ with zero shift and zero error, establishing Theorem~\ref{thm:povm43}. Applying Theorem~\ref{thm:transfer} immediately yields Theorem~\ref{thm:mdo}.
\end{proof}

\begin{table}[t]
\centering
\caption{Exact disjoint proof-family partition covering all $353$ $S_3 \times S_4$-orbits and $40{,}876$ facets of $P_{(2,2,2)}(4,3)$. Single-anchor accounting lists only the $17$ orbits disjoint from the $141$ two-factor proofs (out of $36$ checked single-anchor certificates overall).}
\label{tab:families}
\footnotesize
\setlength{\tabcolsep}{7pt}
\begin{tabular}{@{}lrrl@{}}
\toprule
Disjoint proof family & Orbits & Facets & Proof mechanism / exact check \\
\midrule
Two-factor partial-transpose Gram & $141$ & $13{,}822$ & Prop.~\ref{prop:twofactor}; $3{,}952$ Gram blocks, Bareiss \\
Single-anchor conditional coupling & $17$ & $1{,}512$ & Cor.~\ref{cor:anchors}; $|S|=1$, $d \in \{1,2\}$ \\
Conic multi-anchor coupling & $5$ & $576$ & Cor.~\ref{cor:anchors}; Orbits $57,61,62,182,247$, $d=2$ \\
Three-row local reduction (Orbit~152) & $1$ & $48$ & Prop.~\ref{prop:orbit152}; row-$2$ independence + $\POVM(3,3)$ \\
Exterior-volume SVD bound (Orbit~97) & $1$ & $72$ & Prop.~\ref{prop:orbit97}; $90$-word identity + SVD bound \\
Three-factor partial-transpose Gram & $188$ & $24{,}846$ & Thm.~\ref{thm:threefactor} \& Prop.~\ref{prop:bareiss}; $337{,}272$ blocks \\
\midrule
\textbf{Total proved} & \textbf{353} & \textbf{40,876} & \textbf{0 open orbits, 0 open facets, 0 shifts} \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[t]
\centering
\caption{Aggregate exact-arithmetic audit statistics verified identically across all $188$ three-factor certificates ($337{,}272$ PSD blocks) and the complete $353$-orbit polytope census.}
\label{tab:audit}
\footnotesize
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lrl@{}}
\toprule
Verified finite quantity & Exact count & Verification invariant \\
\midrule
Polytope orbits / facets / ridges & $353$ / $40{,}876$ / $1{,}739{,}943$ & Exact rank $29$; $100\%$ ridge closure \\
Three-factor PSD blocks & $337{,}272$ & $188 \times (336 + 3 \times 486)$ blocks \\
Restricted rows and columns & $1{,}949{,}184$ & $188 \times (3{,}375 + 3 \times 2{,}331)$ \\
Positive integer Bareiss pivots & $1{,}275{,}233$ & Exact remainder $0$ on every update \\
Verified exact kernel columns & $673{,}951$ & Direct $Hz=0$; sum with pivots $= 1{,}949{,}184$ \\
Stored three-factor Gram entries & $21{,}031{,}560$ & $188 \times 3 \times 37{,}290$ entries ($D \in [2^{30}, 2^{43}]$) \\
Negative pivots / shifts / mismatches & $0$ / $0$ / $0$ & Zero floating-point proof arithmetic \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Dual Independent Zero-Float Verifiers and Independent Referee Audits}

All finite data, SHA-256 checksums ($201$ tracked entries covering $196$ data files, $4$ verifier and build files, and $1$ tamper-test driver), and verification code are archived at the pinned public repository commit and verified digests:
\begin{center}
\footnotesize
\begin{tabular}{@{}ll@{}}
Repository: & \url{https://github.com/9mdlr975/marcus-de-oliveira-povm43} \\
Git commit: & \tcode{320164a34424f817644a20b72054b3959e21f543} \\
\tcode{SHA256SUMS} SHA-256: & \tcode{07ad4907286609e9cfa7731044f72769610ad8651b3354e2fde8724ec9a574f6} \\
Ledger SHA-256 ($34{,}385$~B): & \tcode{65385b9daf9677ae9d38bb17c8570f4b5838b865448fd251f2d2a444edb1a87a}
\end{tabular}
\end{center}
To eliminate single-implementation risk in the finite certificate layer, the exact replay is implemented independently in two languages with zero floating-point proof arithmetic anywhere in either verification path:

\begin{enumerate}
  \item \textbf{Standalone Python standard-library verifier} (\code{verifiers/verify\_all\_353\_exact.py}): uses only Python's built-in arbitrary-precision \code{int} and \code{fractions.Fraction}, with zero third-party packages. It refuses optimized mode (\code{-O}, preventing assertion stripping), installs JSON \code{parse\_float}, \code{parse\_constant}, and \code{object\_pairs\_hook} guards rejecting decimal literals, nonstandard numeric constants (\code{NaN}/\code{Infinity}), and duplicate keys (with subsequent strict \code{type(x) is int} checks on all integer certificate fields), requires exact little-endian \code{int64} \code{.npy} headers, verifies \code{SHA256SUMS} internally, reconstructs the moment ranks ($48, 30, 27$), checks all $353$ orbit representatives and all $1{,}739{,}943$ ridges via exact integer double description, checks all $141$ two-factor ($3{,}952$ stored Gram blocks plus $3{,}406$ projected residual checks), $36$ single-anchor ($17$ additional orbits beyond the two-factor family), $5$ conic-anchor (including canonical key and ID-range checks), Orbit~152, and Orbit~97 identities, verifies all $720$ Laplace sign permutations and four partial-transpose bijections on the $37{,}290$ slots, constructs and checks every integer contraction kernel $A_B K_B = 0$, and executes exact Bareiss elimination (Proposition~\ref{prop:bareiss}) across all $337{,}272$ three-factor blocks. Single-process end-to-end replay on the pinned commit exited~$0$ in $57.62\text{ s}$ on CPython~3.15.3 (archived wall time).

  \item \textbf{Independent compiled C++20/GMP verifier} (\code{verifiers/cpp/verify\_all\_353.cpp}): compiles cleanly with zero warnings under Apple Clang~21.0.0 (\code{-std=c++20 -O3 -Wall -Wextra}) and GMP~6.3.0, independently parses the same JSON and \code{.npz}/\code{.npy} archives using GMP arbitrary-precision integers and rationals (\code{mpz\_class}, \code{mpq\_class}) with zero \code{float}/\code{double} proof arithmetic (with \code{SHA256SUMS} checked by the companion checksum command), and independently re-derives the facet census, ridge closure, contraction kernels, and Bareiss Schur-complement checks across all $353$ orbits. End-to-end replay on the pinned commit exited~$0$ in $21.45\text{ s}$ (archived wall time), emitting a $34{,}385$-byte JSON ledger byte-identical to the Python verifier's output (SHA-256 \tcode{65385b9daf9677ae...} above) and matching every count in Tables~\ref{tab:families} and~\ref{tab:audit}. As an additional unit check, the compiled Bareiss routine matched the exact principal-minor PSD criterion on all $5^6 = 15{,}625$ symmetric $3 \times 3$ matrices with entries in $\{-2, \dots, 2\}$ (accepting all $241$ PSD matrices).

  \item \textbf{Automated dual-verifier rejection controls and independent cross-family audits:} An automated tamper suite (\code{tests/tamper.py}, updating temporary manifests so checksum checks cannot mask arithmetic failures) verifies that both Python and C++20/GMP reject all six adversarial mutations with exit code~$1$: copying Orbit~199's witness and scale onto Orbit~0 (leaving Orbit~199 unchanged), lowering a single slack entry of Orbit~0 from $2$ to $1$, dropping Orbit~0's certificate file, injecting a floating-point literal (\code{1.0}) into JSON, writing a non-canonical conic key (\code{057}), and inserting an out-of-range conic key (\code{353}). An earlier third-family audit of the initial proof bundle and Python verifier re-derived all $1{,}739{,}943$ ridges from scratch (plus brute-force $28$-subset verification on all $253$ representatives with at most $32$ tight vertices, and a deletion control confirming that removing Orbit~337 breaks closure on all $23$ neighboring representatives), validated Bareiss elimination against an independent rational oracle on $6{,}000$ random symmetric matrices ($3{,}318$ non-PSD), tested all $54$ single-unit slack reductions on Orbits~337 and~199, and ran exact Gaussian-rational complex $U(6)$ block checks on two unitaries across seven three-factor orbits ($337, 190, 101, 199, 216, 0, 227$), alongside separate checks on the other proof families and $4{,}000$ random draws ($500$ Haar orthogonal and $3{,}500$ Haar unitary; minimum observed value approximately $4.03 \times 10^{-8}$, zero negative evaluations). A subsequent cross-family manuscript and reproducibility referee audit on commit \tcode{320164a} independently re-verified all $201$ manifest entries, rebuilt and re-ran both verifiers to the identical $34{,}385$-byte ledger, re-ran all six tamper controls and all $15{,}625$ $3 \times 3$ Bareiss tests, and prompted the theorem-statement, proof, and attribution refinements incorporated in this paper.
\end{enumerate}

\subsection{Explicit Trust Boundary and Path to Lean~4 Formalization}

We state the trust boundary explicitly:
\begin{itemize}
  \item \textbf{Human-readable analytic proofs (Sections~\ref{sec:reduction}--\ref{sec:threefactor}):} The rank-one transfer (Lemma~\ref{lem:rank-transfer}), small-rank projection-DPP coupling (Lemma~\ref{lem:small-rank}), Weinstein-Aronszajn transfer (Theorem~\ref{thm:transfer}), signed Laplace expansion (Proposition~\ref{prop:signed-laplace}), double-description and dual-graph completeness (Lemma~\ref{lem:closure}), conditional coupling (Lemma~\ref{lem:cond-coupling}), Orbit~152 and Orbit~97 inequalities (Propositions~\ref{prop:orbit152} and~\ref{prop:orbit97}), two-factor and three-factor reductions (Proposition~\ref{prop:twofactor} and Theorem~\ref{thm:threefactor}), real-to-complex PSD lift (Lemma~\ref{lem:real-to-complex}), and soundness of Bareiss elimination (Proposition~\ref{prop:bareiss}) are proved in full mathematical detail in this manuscript and have undergone independent AI-assisted mathematical audits (Table~\ref{tab:compute}), not human peer review; they have \textbf{not been formalized or checked line by line in a proof assistant}.
  \item \textbf{Machine-checked finite certificates:} All finite rank, census, ridge-closure, identity, kernel, and Bareiss PSD computations (Table~\ref{tab:audit}) are checked with zero floating-point proof arithmetic by two independent implementations (Python stdlib and C++20/GMP), but are \textbf{not yet Lean-kernel formalized}.
\end{itemize}

A natural staged formalization programme in Lean~4 separates these two layers cleanly: first, formalizing the analytic reduction chain (reusing Naimark dilation, projection-DPP domination, and Weinstein-Aronszajn machinery where available, cf.~\cite{Petkov2026}) to obtain a conditional theorem that rank-$(2,2,2)$ $\POVM(4,3)$ implies Theorems~\ref{thm:povm43} and~\ref{thm:mdo}; second, formalizing verifier soundness and replaying the finite archive (the public \code{data/} directory contains $196$ files, including $188$ compressed \code{.npz} archives storing $21{,}031{,}560$ integer Gram entries; a separate uncompressed binary export layout designed for future Lean ingestion would span $192$ files totaling $169{,}239{,}200$ bytes). Because positive Bareiss pivots reach up to $1{,}728$ bits on the $90 \times 90$ disjoint-triple block (as observed in an instrumented replay producing the identical ledger), direct in-kernel Bareiss reduction is computationally expensive, whereas re-encoding the $188$ three-factor certificates as integer Cholesky/diagonal-dominance witnesses on stabilizer-quotiented blocks provides a practical route to full kernel-checked Lean verification in future work.

\subsection{AI-Assistance and Compute Hardware Disclosure}

This work used AI assistance under human direction across three model families on two Apple Silicon laptops (Apple~M4~Pro, $14$-core, $48\text{ GiB}$; Apple~M5~Pro, $18$-core, $48\text{ GiB}$). Table~\ref{tab:compute} lists exact models and effort levels for all completed stages through the pre-submission referee revision (excluding exploratory runs).

\begin{table}[htbp]
\centering
\caption{Models and effort levels used for the completed proof, verification, audit, and manuscript stages through the pre-submission referee revision (all local computation ran on Apple~M4~Pro and Apple~M5~Pro laptops).}
\label{tab:compute}
\footnotesize
\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}lll@{}}
\toprule
Stage & Model & Effort \\
\midrule
Reductions, census, two-factor/anchor/Orbit~97 proofs, final $67$ three-factor certs & \tcode{gpt-6.3-astra} & \tcode{max} \\
Standalone Python exact verifier (\code{verify\_all\_353\_exact.py}) & \tcode{gpt-6.3-astra} & \tcode{max} \\
Conic multi-anchor proofs and initial $121$ three-factor exact certificates & \tcode{gemini-4-neon} & \tcode{xhigh} \\
Independent third-family mathematical and verifier audit & \tcode{claude-fable-5-2} & \tcode{high} \\
Independent compiled C++20/GMP zero-float verifier and public archive & \tcode{gpt-6.3-astra} & \tcode{xhigh} \\
Independent cross-family manuscript and reproducibility referee audit & \tcode{gpt-6.3-astra} & \tcode{high} \\
Independent blind manuscript, verification, and visual referee audit & \tcode{claude-opus-5-5} & \tcode{max} \\
Research manuscript authorship, revision, and typesetting & \tcode{gemini-4-neon} & \tcode{xhigh} \\
\bottomrule
\end{tabular}
\end{table}

\end{document}